\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=29mm,top=26mm,bottom=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{fancyvrb}
\usepackage{upquote}
\usepackage[bottom]{footmisc}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Twisted permutation traces and matrix-free operators on SU(3)-invariant symmetric tensors},pdfauthor={Zi-Yang Lin and Yang-Guang Yang},pdfsubject={Representation theory and numerical linear algebra}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dd}{\mathrm d}
\newcommand{\ar}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi: #1}}
\newcommand{\fin}{\qed}
\newcommand{\ind}{\mathbf 1}
\newcommand{\HH}{\mathcal H}
\newcommand{\ct}{\operatorname{CT}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Sym}{\operatorname{Sym}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\begin{document}
\begin{center}
{\LARGE\bfseries Twisted permutation traces and matrix-free\\[3pt] operators on $\mathrm{SU}(3)$-invariant symmetric tensors\par}
\vspace{12pt}
{\large Zi-Yang Lin\textsuperscript{1,2}\qquad
\href{https://orcid.org/0000-0001-9236-7544}{Yang-Guang Yang}\textsuperscript{*}\par}
\vspace{6pt}
{\small
\textsuperscript{1}State Key Laboratory of Heavy Ion Science and Technology,\\
Institute of Modern Physics, Chinese Academy of Sciences, Lanzhou, Gansu, 730000, China\\[2pt]
\textsuperscript{2}School of Nuclear Science and Technology, University of Chinese Academy of Sciences,\\
Beijing, 100049, China\par}
\end{center}
\begingroup
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
\footnotetext[1]{Corresponding author. \href{mailto:yangyangguang1991@gmail.com}{\texttt{yangyangguang1991@gmail.com}}}
\endgroup
\begin{abstract}
Starting from established folding and cycle-index formulas, we give explicit permutation traces twisted by negative transposition on invariant tensor powers of the adjoint representation of $\mathrm{SU}(D)$. We express the traces as cycle products on a compact symplectic or odd orthogonal group and give self-contained proofs in our sign convention. For odd $D$ we determine which involution eigenspace is larger on each label orbit. For odd dimension and odd tensor order their dimensions agree precisely for distinct labels. In dimension three a single Laurent variable suffices, and the identity traces in even order are the classical Catalan multiplicities. We apply the character formulas to a family of self-adjoint operators on constrained symmetric tensors. Orbit isometries give a matrix-free product coupling adjacent orders. We prove work and storage bounds, a normwise error estimate for symmetric-power transforms and a rational inertia formula for the two-slot block. We construct rational symmetric pencils for all finite systems with rational multipliers. Separating two centre coordinates gives a characteristic polynomial identity across budgets and weights. It bounds the number of distinct eigenvalues in a space of dimension 3,817,727 and, with certified inertia counts, proves exact double eigenvalues in three smaller examples. The centre projector has polynomial and orthogonal-factor realizations. We give an error bound for the latter and a positive block preconditioner from standard matrix inequalities. Its finite numerical comparisons include a case that does not attain the requested tolerance.
\end{abstract}
\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 20G05. Secondary 15A22, 65F15.}
\section{Introduction}
The adjoint representation $V=\mathfrak{sl}_3(\mathbb C)$ has a natural involution $C(X)=-X^t$. It normalizes the group action and preserves
$W_n=(V^{\otimes n})^{\mathrm{SU}(3)}$. The symmetric group acts on $W_n$ by permuting tensor factors. If additional labels have repetitions, a single dimension such as $\dim W_n$ gives insufficient information for allocating a basis. One needs the traces of permutations on both eigenspaces of $C^{\otimes n}$.

A one-variable functional and a finite symmetric-group calculation give the traces. The identity cycle type yields a closed formula for the dimension difference. This difference vanishes in odd order, yet a repeated label always gives a strictly larger minus space at that order. Theorems 4 and 5 explain this phenomenon by reducing the twisted character to a cycle integral in smaller rank and the orbit difference to an ordinary invariant multiplicity. The second part of the paper uses those dimensions in a matrix-free product. We specify the operator by its ordered matrix elements, prove the reduced action by orbit isometries and give bounds for the numerical evaluation of its polynomial coefficients. Theorems 11 and 12 give a rational pencil and a relation between weights that explains three observed multiplicities. Theorems 13 and 14 provide the centre filter and a positive preconditioner, respectively. These statements separate algebraic identities from finite-precision and iteration claims.

Twisted conjugation and twining characters admit a general description in terms of orbit groups \cite{fss,zer}. Earlier low-order $\mathrm{SU}(3)$ invariant tensors and relations among them were studied by Dittner \cite{dittner,dittner2}. The centralizer of adjoint tensor powers in the stable range is related to derangements \cite{bd}. Orthogonal multiplet bases for arbitrary tensor orders and group dimension are constructed by Keppeler and Sj\"odahl \cite{ks}. Recent general-$D$ tensor-product algorithms use pairs of Young diagrams to track irreducible components uniformly in $D$ \cite[Algorithm~5]{kst}. These are established methods for the internal decomposition. Here we retain the transpose action and individual permutation cycles, including outside the stable range. Our proof uses Schur orthogonality, branching and the symplectic invariant rule. The separation of group structure from variable coefficients also appears in symmetry-adapted tensor decompositions \cite{singh}. Orthonormal changes of basis for high-rank Cartesian tensors also appear in equivariant learning \cite{shao}. Our setting requires simultaneous permutation invariance and maps between different tensor orders. The polynomial transformations are symmetric powers of two-dimensional orthogonal matrices. Their recursion is related to the degree recursions used for rotation matrices \cite{risbo}. We derive the error bound for the normalization used here.

\paragraph{Attribution and scope.}
The reduction of twining characters to orbit groups is classical
\cite{fss,zer}. The character average involving $g\bar g$ is the compact-group
version of the twisted Frobenius--Schur mechanism of Kawanaka and Matsuyama
\cite{km}; here it follows directly from Schur orthogonality. The Weyl
integration, Schur--Weyl, branching, Pieri and cycle-index steps are standard
\cite{fh,macdonald}. In particular, the Catalan number in (2) is the classical
multiplicity in a tensor power of the two-dimensional symplectic module.
Disconnected extensions, their adjoint actions and integration formulas
were studied by Bourget, Pini and Rodr\'iguez-G\'omez
\cite[Sections 2.1.1--2.1.2]{bourget} and by Arias-Tamargo, Bourget, Pini and
Rodr\'iguez-G\'omez \cite[Sections 2, 3.1.2 and 3.3]{arias}.
For even $D$, the orthogonal and symplectic representatives in
\cite{arias,henning} have different unaveraged adjoint characters; they
must be distinguished when translating disconnected-component formulas.
Their inner-related actions nevertheless coincide on the invariant tensor
spaces considered here. Indeed, if $C'=\operatorname{Ad}(h)C$, then
$(C')^{\otimes n}|_{W_n}=C^{\otimes n}|_{W_n}$, since $C^{\otimes n}$
preserves $W_n$ and the diagonal action of $h$ is the identity there.
Consequently every $P_\sigma$-twisted invariant trace is unchanged by
this inner change of representative. We fix $C(X)=-X^t$ throughout,
including its scalar sign as an intertwiner. These earlier works supply
antecedents for the disconnected-group integration and convention choices.
The tensor-invariant twining formula is also established by Hong and Shen
\cite[Theorem~1.1]{hongshen}, in the highest-weight-fixed normalization.
A particularly close antecedent is Gr\'af, Henning, Lu, Melia and Murayama
\cite[Tables 3--5, equation (3.18), Appendix B]{graf}. They give the
$\mathrm{SU}(2l+1)$ to symplectic and $\mathrm{SU}(2l)$ to odd-orthogonal
folding measures, the adjoint characters on the disconnected component,
and the distinct odd- and even-power factors in the plethystic expansion.
The cycle factors in Theorems 1 and 4 and the corresponding plethystic
product (7a) are explicit forms of that established mechanism. We give a
self-contained derivation fixing $C=-{}^t$, and claim no priority for the
folding, these cycle factors, the Catalan interpretation or the
Molien/cycle-index principle. The stabilizer sign consequence in Theorem 5
is derived from these formulas and classical symplectic invariants.
The paper also combines those counts with the specific finite operators,
rank and storage bounds, rational pencils and centre decomposition defined
below. Standard ingredients are attributed where used; computational
reproducibility alone is not a claim of mathematical novelty.
Character-value formulas at involutions and torsion elements
\cite{karmakar,npp} provide related context. Karmakar's more recent work
\cite[Theorem~8.2]{karmakar26} also evaluates outer-involution traces in
type $E_6$ through the twining character formula. Thus the use of an outer
automorphism itself is not a novelty claim here. Our calculation concerns
negative transposition on $\mathrm{SU}(D)$ adjoint tensor invariants together
with an arbitrary permutation, resolved into its individual cycles.
The orthogonal symmetric-power construction uses standard representation
functors. The weighted-transpose identity and symmetric-power recurrences
are developed, for example, in \cite[Section~2]{feinsilver}; our stated
finite-precision bound is for normalization (8).
Recent cyclic-tensor and character-twisted Frobenius--Schur formulations
include \cite{mizukawa}, whose setting is finite groups. Its cycle-trace
identity is related background, not a replacement for the compact-group
stabilizer and operator arguments here.
Likewise the positive preconditioner below uses Gershgorin bounds and norm
inequalities, and the numerical solver is the established LOBPCG method
\cite{knyazev}, without a new general convergence claim.

\section{A one-variable trace formula}
Let $\sigma\in S_n$ have cycle lengths $p=(r_1,\dots,r_k)$, counting repetitions. Write $P_\sigma$ for the corresponding permutation and
\[
 H_b(p)=\tr_{W_n}\big(P_\sigma(C^{\otimes n})^b\big),\qquad b\in\{0,1\}.
\]
For $c=\pm1$, denote the two subspaces by $W_n^c$ and their characters by $\xi_c=(H_0+cH_1)/2$. We put $W_0=\mathbb C$. All traces below use this choice of sign for $C$.

\begin{theorem}\label{result:theorem-1}
Define symmetric Laurent polynomials
\[
 L_r(z)=\begin{cases}
 -(z^r+z^{-r}),& r\text{ odd},\\
 (1+z^{r/2}+z^{-r/2})^2-1,&r\text{ even}.
 \end{cases}
\]
Then
\[
 H_1(p)=\ct_z (1-z^2)\prod_{r\in p}L_r(z). \tag{1}
\]
In particular,
\[
 \dim W_n^+-\dim W_n^-=
 \begin{cases}0,&n\text{ odd},\\
 \displaystyle\frac{1}{m+1}\binom{2m}{m},&n=2m.
 \end{cases} \tag{2}
\]
\end{theorem}

The identity value at odd order does not determine the character. For instance $H_1(1,2)=-2$.

\par\noindent\textit{Proof.}
Integrate with respect to Haar probability on $G=\mathrm{SU}(3)$. The group average is the orthogonal projector onto $W_n$. The identity
$C\Ad(g)C=\Ad(\bar g)$ gives
\[
 H_1(p)=\int_G\prod_{r\in p}\tr_V(Y^r)\,\dd g,\qquad Y=\Ad(g)C.
\]
Here the factorization follows by following a basis index around each cycle. Set $U=g\bar g$. Its conjugate is similar to $U$, and $U$ is unitary of determinant one. Hence its eigenvalues can be written $1,z,z^{-1}$. For $r=2l$, $Y^r=\Ad(U^l)$ and removing scalars gives $L_r$. For $r=2l+1$ put $A=U^l g$. On all matrices the action is $X\mapsto-AX^tA^{-1}$, whose trace is $-\tr(A\bar A)$ by evaluation on the matrix units. Since $A\bar A=U^{2l+1}$ and the scalar eigenspace contributes $-1$, the trace on $V$ is again $L_r$.

It remains to identify the integral on symmetric Laurent polynomials in $z$. We claim
\[
 \int_G F(z)\,\dd g=\ct_z(1-z^2)F(z),\qquad F(z)=F(z^{-1}).\tag{3}
\]
Such polynomials are generated as an algebra by $z+z^{-1}=\tr U-1$, hence are linear combinations of Schur polynomials $s_\lambda(1,z,z^{-1})$, $\ell(\lambda)\le3$. The integral of each is one. Indeed the polynomial representation $D_\lambda$ can be realized in an orthonormal tensor basis defined over the reals using real Young symmetrizers and the inherited inner product. It remains irreducible on $G$ and satisfies $D_\lambda(\bar g)=\overline{D_\lambda(g)}$. In dimension $d$, Schur orthogonality gives
\[
 \int_G\tr(D_\lambda(g)\overline{D_\lambda(g)})\,\dd g
 =\sum_{i,j}\delta_{ij}/d=1.
\]
The branching rule \cite{fh,macdonald} writes $s_{(a,b,c)}(1,z,z^{-1})$ as the sum of $s_{(u,v)}(z,z^{-1})$ over $a\ge u\ge b\ge v\ge c$. Each summand is $z^{u-v}+z^{u-v-2}+\cdots+z^{v-u}$. Its functional in (3) is zero except when $u=v$, which forces $u=v=b$ and gives one. This proves (3) and (1). At the identity the product is $(-z-z^{-1})^n$. Its constant term after multiplication by $1-z^2$ vanishes for odd $n$ and equals $\binom{2m}{m}-\binom{2m}{m-1}$ for $n=2m$. For cycle type $(1,2)$ set $a=z+z^{-1}$. The product is $-a(a^2+2a)$ and (3) gives $-2$.\fin

\paragraph{Computational consequence.}
Intermediate Laurent polynomials have support in $[-n,n]$. Since each factor has at most five terms, (1) takes $O(nk)$ integer operations and $O(n)$ coefficients, each of $O(n+1)$ bits by the coefficient one-norm bound $8^k$. Equation (2) alone concerns the identity. More generally, if all cycles are odd and $n$ is odd, every exponent in the product in (1) is odd and the twisted trace vanishes.

\subsection{Two independent ways to compute the characters}
For the ordinary trace, Weyl integration in simple-root variables gives
\[
 H_0(p)=\ct_{x,y}(1-x)(1-y)(1-xy)\prod_{r\in p}D(x^r,y^r),\tag{4}
\]
where $D(x,y)=2+x+x^{-1}+y+y^{-1}+xy+(xy)^{-1}$. The factor with three positive roots suffices because the character product is Weyl invariant. Equivalently one extracts the trivial highest-weight coefficient by the Weyl denominator.

For an independent calculation let $S$ range over subsets of the labelled cycles, $p_S$ their list of lengths and $q=\sum_{r\in p_S}r$. Write $p_S^2$ for the cycle type of the squared permutation. For the irreducible characters $\chi_\lambda$ of $S_q$ put
\[
 F_0(p_S)=\sum_{\lambda\vdash q,\ \ell(\lambda)\le3}\chi_\lambda(p_S)^2,\qquad
 F_1(p_S)=\sum_{\lambda\vdash q,\ \ell(\lambda)\le3}\chi_\lambda(p_S^2).
\]
\begin{proposition}\label{result:proposition-2}
For both $b=0,1$,
\[
 H_b(p)=(-1)^{bn}\sum_S(-1)^{k-|S|} F_b(p_S). \tag{5}
\]
\end{proposition}

\textit{Proof.}
For the full endomorphism space of $\mathbb C^3$, Schur--Weyl duality identifies the invariant endomorphisms of the $q$th tensor power with the sum of endomorphism spaces of the indicated Specht modules. In real orthogonal bases, permutation conjugation acts there by $X\mapsto R X R^t$, with trace $(\tr R)^2$. Composing with ordinary transpose gives trace $\tr R^2$, by the matrix-unit formula. Transposition on these summands is ordinary transpose because the permutation algebra spans the centralizer and transpose sends each permutation to its inverse. Replacing the full matrix space by its traceless part removes the scalar line, on which ordinary transpose is $+1$. In a permutation trace, a choice of the scalar summand contributes only on entire cycles. Inclusion--exclusion therefore gives the sum in (5). The minus sign in $C$ contributes $(-1)^n$ in the twisted case.\fin

\section{Orbit dimensions with three constraints}
Give each slot an orthonormal label $a=(k,h,p,q)$ with $k\ge1$, $h\in\{-1,1\}$ and $p,q\ge0$ integers. Set its cost to $1+p+q$ and weight to $h+p-q$. Tensor $n$ slots, each also carrying $V$ with inner product $2\tr(X^*Y)$. Fix the sum of indices $K$, cost at most $B$ and total weight $J$. Impose group invariance, simultaneous permutation invariance and involution eigenvalue $c$. Call the resulting space $\HH_n^c$.

\begin{theorem}\label{result:theorem-3}
Let $z_p=\prod_j j^{m_j}m_j!$ for $m_j$ cycles of length $j$. Set
\[
 P(x,y,t)=\frac{xy(t+t^{-1})}{(1-x)(1-yt)(1-y/t)}.
\]
Then
\[
 \dim\HH_n^c=[x^K y^B t^J]\frac1{1-y}
 \sum_{p\vdash n}\frac{\xi_c(p)}{z_p}\prod_{r\in p}P(x^r,y^r,t^r).\tag{6}
\]
For an orbit $o$ of sorted labels let $G_o$ be its stabilizer and $D(o)=n!/|G_o|$. Its width is $|G_o|^{-1}\sum_{\sigma\in G_o}\xi_c(\sigma)$. If $Q_o$ is an orthonormal basis matrix for the stabilizer fixed space inside $W_n^c$, the coefficient of a string $\pi o$ is
\[
 x(\pi o)=D(o)^{-1/2}\rho(\pi)Q_o x_o, \tag{7}
\]
where $\rho$ is the representation of permutations on $W_n^c$. This is an isometry onto the admissible orbit space.
\end{theorem}

\textit{Proof.} This is the character-weighted cycle-index formula \cite{macdonald}. Take the trace of the permutation average. A fixed label string is constant on each cycle and contributes the corresponding factor of $P$. Summing over conjugacy classes gives (6), with $1/(1-y)$ implementing the inequality. The trace of the stabilizer average gives the width. Formula (7) is independent of coset representatives by the defining property of $Q_o$. Its squared norm sums to $\|x_o\|^2$ over distinct strings. Conversely an invariant array is determined by its value at $o$, necessarily fixed by $G_o$.\fin

\paragraph{Weight support.}
The elementary bound
\[
 |J|\le\sum_{i=1}^n|h_i+p_i-q_i|
 \le n+\sum_{i=1}^n(p_i+q_i)\le B
\]
is the support bound used in dimension algorithms. One must not replace
$B$ by $B-n$: the signs $h_i$ also contribute to the weight. Already for
$n=2$, $c=+$, $B=2$ and $J=2$, both signs are positive and all exponents
vanish. The invariant tensor is the symmetric trace pairing, so the dimension
is the number $\lfloor K/2\rfloor$ of unordered positive index pairs with
sum $K$. It is seven at $K=14$ and one at $K=2$.

\paragraph{The smallest repeated-label example.}
In order three the invariant tensors are spanned by the alternating bracket form and the symmetric cubic trace. The former has eigenvalue $+1$ under negative transposition and the latter $-1$. A label orbit of type $(2,1)$ has widths zero and one, respectively, since its stabilizer contains a transposition. With all labels distinct both widths are one.

\subsection{A product formula for the signed difference}
Write $a$ for a slot label and $v_a=x^k y^{1+p+q}t^{h+p-q}$. Introduce a formal order variable $u$ and put $w_a=uv_a$. The twisted part of (6) has a direct expression without cycle partitions.

\noindent\textbf{Corollary.} The difference $\dim\HH_n^+-\dim\HH_n^-$ equals the coefficient of $u^n x^K y^B t^J$ in
\[
 \ct_z\frac{1-z^2}{1-y}
 \prod_a\frac{1}{
 (1-w_a^2)(1-zw_a^2)(1-z^{-1}w_a^2)(1+zw_a)(1+z^{-1}w_a)} .
 \tag{7a}
\]
\textit{Proof.} In the cycle index the contribution of cycles of length $r$ is the exponential of $L_r(z)\sum_a w_a^r/r$. Multiply over $r$. For a single label, the odd powers come from $-\log(1+zw)-\log(1+z^{-1}w)$. These terms also supply $(z^r+z^{-r})/r$ at even powers. The remaining even contributions are the logarithms of the first three reciprocal factors. This proves the product identity. At each fixed total index and budget only finitely many labels contribute.\fin

\paragraph{An exact example.}
Restricting to orders two through five, at $(K,B,J)=(14,11,0)$ coefficient extraction in (6) yields
\begin{center}\small
\begin{tabular}{@{}crrrrr@{}}\toprule
$c$ & Order 2 & Order 3 & Order 4 & Order 5 & Total\\\midrule
$+$&1,367&22,580&428,953&1,514,032&1,966,932\\
$-$&0&22,868&251,751&1,576,176&1,850,795\\\bottomrule
\end{tabular}
\end{center}
A short way to reproduce the integers is to separate $P$ into $x/(1-x)$ and $y(t+t^{-1})/((1-yt)(1-y/t))$. For each partition the index factor contributes $[x^{K-n}]\prod_{r\in p}(1-x^r)^{-1}$. For a cycle of length $r$ and cost $rd$, $d\ge1$, the allowed weight exponents are $r(h+2j-d+1)$ for $h=\pm1$, $0\le j<d$, with multiplicity. Convolving these short lists and discarding costs above $B$ gives the second factor. In particular, the full dimension is $3{,}817{,}727$, and the signed difference is $116{,}137$. In increasing order the four contributions are $1{,}367$, $-288$, $177{,}202$ and $-62{,}144$.

\section{Twisted characters in arbitrary dimension}
\label{sec:fold}
Write $H_1^{(D)}$ for the twisted trace with $V=\mathfrak{sl}_D(\mathbb C)$ and $C(X)=-X^t$. Proposition 2 extends verbatim on replacing the length bound by $D$. There is also a reduction to a group of rank $\lfloor D/2\rfloor$.

The following is the cycle-resolved adjoint specialization of the classical
folding construction; see especially \cite[Tables 3--5 and Appendix B]{graf}.
The proof also specifies the negative-transpose sign without relying on a
choice of sign for a disconnected-component character.

\begin{theorem}[cycle form of folding]\label{result:theorem-4-cycle-form-of-folding}
Let $D\ge2$. In the first row of the table let $p_j=\tr(F^j)$ for $F$ Haar distributed in the compact symplectic group $\mathrm{USp}(2l)$. In the second let $q_j=\tr(G^j)$ for $G$ Haar distributed in $\mathrm{SO}(2l+1)$. Then $H_1^{(D)}(p)$ is the integral of the product of the cycle factors below, with the same group element for every factor.
\begin{center}
\begin{tabular}{@{}ccc@{}}\toprule
Dimension & Odd cycle $r$ & Even cycle $2j$\\\midrule
$D=2l+1$ & $-p_r$ & $p_j^2+2p_j$\\
$D=2l$ & $q_r$ & $q_j^2-2q_j$\\\bottomrule
\end{tabular}
\end{center}
In particular the identity trace is the invariant multiplicity of the corresponding defining tensor power, with the factor $(-1)^n$ in odd dimension. In odd dimension the multiplicity vanishes for odd $n$.
\end{theorem}

For comparison with \cite[Theorem~1.1]{hongshen}, put
$J_D e_i=(-1)^{i-1}e_{D+1-i}$. The pinned diagram automorphism
$\operatorname{Ad}(J_D)C$ acts on the adjoint highest vector $E_{1D}$
by $(-1)^D$. Its highest-weight-fixed lift is therefore
$(-1)^D\operatorname{Ad}(J_D)C$, whose tensor power on $W_n$ is
$(-1)^{Dn}C^{\otimes n}$. This explains the sign in the identity
specialization and identifies that specialization with the established
tensor-invariant twining formula. Multiplying an intertwiner by $-1$
changes an order-$n$ twisted trace by $(-1)^n$; an inner change of
representative does not.

In the folded variables of \cite{graf}, take $\widetilde y_i=z_i$.
The even-power adjoint characters are $(1+p_j)^2-1$ and $(q_j-1)^2-1$.
For odd powers our fixed involution selects the intrinsic signs $-1$ in
odd dimension and $+1$ in even dimension. These signs are fixed directly
by $C=-{}^t$: on the adjoint module $\tr C=1-D$, and for $D\ge3$
the invariant cubic $\tr(X^3)$ is $C$-odd. Inner conjugation does not
change the latter test. This fixes the convention independently of a
representative chosen for the disconnected component.

\par\noindent\textit{Proof.}
Put $U=g\bar g$ as before. The calculation of Theorem 1 works in every dimension. For odd $r$ the trace is $1-\tr U^r$, and for $2j$ it is $(\tr U^j)^2-1$, since the eigenvalues are closed under inversion. The same Schur orthogonality argument gives $\int s_\lambda(U)\,\dd g=1$ for every partition of length at most $D$. We need only compare integrals on symmetric polynomials in these eigenvalues. We use the classical symplectic invariant rule, reviewed in \cite{ven} that
\[
 \int s_\mu(F)\,\dd F=\ind_{\mu_1=\mu_2,\ \mu_3=\mu_4,\ \ldots,\ \mu_{2l-1}=\mu_{2l}},
\]
padding by zeros. In odd dimension the branching of $s_\lambda(1,F)$ contains exactly one interlacing shape with paired rows, namely $(\lambda_2,\lambda_2,\ldots,\lambda_{2l},\lambda_{2l})$. This proves the first row.

In even dimension and for $0<t<1$ the Pieri rule gives
\[
 \int \frac{s_\lambda(F)}{\det(I-tF)}\,\dd F
 = t^{\sum_{i=1}^l(\lambda_{2i-1}-\lambda_{2i})}.
\]
Indeed the reciprocal expands in complete symmetric functions with uniform absolute convergence for fixed $t$. The unique paired shape obtained by adding a horizontal strip is $(\lambda_1,\lambda_1,\ldots,\lambda_{2l-1},\lambda_{2l-1})$. Let $t\uparrow1$. With eigenvalues $z_i^{\pm1}$, $|1-tz_i|^2\ge t|1-z_i|^2$. The Weyl density is proportional to
\[
 \prod_i |1-z_i^2|^2\prod_{i<j}|z_i+z_i^{-1}-z_j-z_j^{-1}|^2 .
\]
Division by $\det(I-F)$ replaces $|1-z_i^2|^2$ by $|1+z_i|^2$, justifying dominated convergence. The new density has mass one by the empty shape. Substitution $z_i\mapsto-z_i$ gives the Weyl density of $\mathrm{SO}(2l+1)$ with the extra eigenvalue $1$. Thus in symmetric polynomial averages $\tr U^j$ can be replaced simultaneously by $(-1)^j(q_j-1)$. Substitution proves the second row. The identity case follows by averaging tensor powers and using the central element $-I$ of the symplectic group.\fin

For fixed $D$ the table gives an integer algorithm. In torus variables use a single Weyl denominator. It is the product of $1-z_i z_j$ and $1-z_i/z_j$ over $i<j$, times $\prod_i(1-z_i^2)$ or $\prod_i(1-z_i)$, respectively. Taking the constant term after multiplication suffices by Weyl invariance. There are $O_D((1+n)^l)$ possible exponents. Multiplication by each cycle costs a bounded number of shifts per coefficient and the bit size is $O_D(1+n)$ by the coefficient one-norm bound.

\subsection{The sign for each stabilizer}
For a tuple of positive label multiplicities $\mathbf m=(m_1,\ldots,m_s)$ summing to $n$, write $\delta_D(\mathbf m)$ for the plus width minus the minus width, using the stabilizer $\prod_i S_{m_i}$.

\begin{theorem}\label{result:theorem-5}
Suppose $D=2l+1\ge3$. Let $E$ be the defining symplectic representation and put
\[
 R=\bigwedge\nolimits^2 E\oplus E,\qquad
 T_m=\bigoplus_{j=0}^{\lfloor m/2\rfloor}\Sym^{m-2j}E\otimes\Sym^j R .
\]
Then
\[
 \delta_D(\mathbf m)=(-1)^n\dim\left(\bigotimes_{i=1}^s T_{m_i}\right)^{\mathrm{USp}(2l)}.\tag{7b}
\]
The difference is strictly positive for even $n$. For odd $n$ it vanishes exactly when all labels are distinct, and is strictly negative otherwise.
\end{theorem}

\par\noindent\textit{Proof.}
Average the cycle products of Theorem 4 over one symmetric group. If $L_r$ denotes its symplectic cycle factor, its generating series is
\[
 \exp\left(\sum_{r\ge1} L_r\frac{w^r}{r}\right)
 =\det(I+w F)^{-1}\det(I-w^2R(F))^{-1}.
\]
The odd coefficients of the logarithm agree immediately. At $2j$ use $2\tr(\wedge^2(F^j))=p_j^2-p_{2j}$. Each term has sign $(-1)^{m-2j}=(-1)^m$, so the coefficient of $w^m$ is $(-1)^m\tr T_m(F)$. Multiplying and averaging proves (7b).

Choose $j=\lfloor m/2\rfloor$ in each factor. Every $\Sym^j R$ contains the trivial module by the invariant alternating form. For $j\ge1$ it also contains a copy of $E$, by multiplying the direct summand $E$ by the $(j-1)$st power of the invariant. Each odd multiplicity supplies one initial copy of $E$. An even number of copies has a nonzero invariant by pairing them. For odd $n$ a repeated label has $j\ge1$ in the indicated choice and supplies one additional copy of $E$ in that factor. The resulting total number of copies of $E$ is even; pairing the copies supplies a nonzero invariant. If no label repeats then $-I$ precludes an invariant at odd order.\fin

At every odd $n\ge3$ the stabilizer $S_2$ with all other labels distinct has nonzero difference. Since the identity trace is zero, a transposition has strictly negative twisted trace. Thus the two odd-order modules are inequivalent. There is no dimension-independent extension of the sign rule to even $D$. For $D=4$ the type $(1^5)$ has twisted trace one by the alternating volume form of $\mathrm{SO}(5)$, whereas the single repeated label of multiplicity three has difference $-1$ by (5).

\section{Pair maps and a bracket embedding}
Use Hermitian generators $T^a$ with $2\tr(T^aT^b)=\delta_{ab}$ and $[T^a,T^b]=\mathrm i f^{abc}T^c$ with summation over $c$. Define $\mathcal I_{ab,p}=f^{pab}/\sqrt3$. The completeness relation
$\sum_a T^a_{ij}T^a_{kl}=(\delta_{il}\delta_{jk}-\delta_{ij}\delta_{kl}/3)/2$
gives $\sum_{ab}f^{pab}f^{qab}=3\delta_{pq}$. Thus $\mathcal I$ is isometric, and equivariance under the group and $C$ follows from bracket preservation.

The first two adjoint factors split as
$\Sym^2 V=1\oplus8_s\oplus27$ and $\wedge^2 V=8_a\oplus10\oplus\overline{10}$ by the Littlewood--Richardson rule. The second copy $8_a$ is the image of $\mathcal I$. We use the pair operator $T_{ab,cd}=\sum_e f^{ace} f^{bde}$ and the swap. On the listed summands the pair eigenvalues $\kappa$ are respectively $3,3/2,-1,3/2,0,0$. Indeed $T$ is minus the inner product of the two adjoint actions, giving $(6-C_2)/2$ by squaring the sum. The Casimir on highest weight $(a,b)$ in this normalization is $(a^2+b^2+ab+3a+3b)/3$. Both pair operators commute with $C^{\otimes n}$.

\begin{proposition}\label{result:proposition-6}
In order $n\ge2$ the number $r_a$ of $8_a$ rows in $W_n^c$ equals $\dim W_{n-1}^c$. The number $r$ of rows with nonzero $\kappa$ is
\[
 r=\tfrac12\big(\xi_c(1^n)+\xi_c(2,1^{n-2})\big)+r_a .
\]
\end{proposition}

\textit{Proof.} The extension of $\mathcal I$ by the identity on the passive slots is unitary from $W_{n-1}^c$ onto the indicated subspace, since the inverse there is its equivariant adjoint. The swap projector counts all symmetric rows. The only additional nonzero rows are those of $8_a$.\fin
\begin{center}
\begin{tabular}{@{}crrrrrr@{}}\toprule
&\multicolumn{2}{c}{$\dim W_n^c$}&\multicolumn{2}{c}{$r$}&\multicolumn{2}{c}{$r_a$}\\
$n$ & $+$& $-$& $+$& $-$& $+$& $-$\\\midrule
2&1&0&1&0&0&0\\3&1&1&1&1&1&0\\4&5&3&4&2&1&1\\5&16&16&12&12&5&3\\\bottomrule
\end{tabular}
\end{center}
All counts in the table follow from (1) and (4). They give integer checks before any orthogonalization.

\section{A family of self-adjoint block operators}\label{sec:operator}
We now define the matrix elements on the ordered arrays in (7). This definition is independent of the reduced algorithm. Use real orthonormal bases (real coefficients in the Hermitian tensor basis) of the invariant tensors adapted to the pair eigenvalue $\kappa$, swap eigenvalue $\epsilon$ and involution $c$. The formulas extend by complex linearity. Work on $\bigoplus_{m=2}^{N}\HH_m^c$. The diagonal blocks are pair forms $E_m$, and the adjacent blocks are $A_n$ and $A_n^*$ between orders $n$ and $n+1$. Arbitrary real factors can multiply $E_m$ and each adjacent pair of blocks.

\subsection{Two-variable polynomial coefficients}
For an ordered pair of indices $i,j$ write $s=i+j$, $\alpha=\sqrt{i/s}$, $\beta=\sqrt{j/s}$. For nonnegative $a,b$ put
\[
 U_{ab}(l)=\sqrt{\frac{l!(a+b-l)!}{a!b!}}[t^l](\alpha t+\beta)^a(\beta t-\alpha)^b. \tag{8}
\]
Set the coefficient to zero outside $0\le l\le a+b$. Abbreviate $u_d=\min(p_d,q_d)$, $m_d=p_d-q_d$ for the two active slots $d=1,2$. For an integer $M$ and $L\ge0$ write
\[
 P=L+\max(M,0),\quad Q=L+\max(-M,0),\quad
 F_M(L)=(-1)^{u_1+u_2+L} U_{p_1p_2}(P)U_{q_1q_2}(Q).
\]
The two residual exponents are $p_1+p_2-P$ and $q_1+q_2-Q$. Write $\nu$ for their minimum. A negative exponent makes the term zero. Swapping both slots sends the second linear coordinate of the orthogonal substitution to its negative. Hence the exchange factor in $F$ is $(-1)^{m_1+m_2-M}$.

\subsection{Ordered definition of the diagonal form}
For each ordered passive string of length $m-2$, keep the active pair first and fix $H=h_1+h_2$. Both $s$ and $m_1+m_2$ are then determined. At each ordered pair $(i,s-i)$ and pair of signs, sum $F_{m_1+m_2}(L)$ times the corresponding ordered coefficients over the exponents. The resulting vectors at each $L$ satisfy pair reflection with sign $\epsilon$. For $H=0$ use the normalized embedding $x\mapsto(x,\epsilon\,\mathrm{rev}(x))/\sqrt2$, with the positive sign first in the first component. For $H=\pm2$ use the $\epsilon$ reflection subspace. Define $D_{ii}=0$, $D_{ij}=(i+j)(2s-i-j)/(i-j)^2$ for $i\ne j$, $U=\boldsymbol1\boldsymbol1^t$ and $v_i=2i/s-1$ on $1\le i,j<s$. Apply
\[
 G=-\frac{m(m-1)\kappa}{2s}
 \begin{cases}
 D+U,& H=\pm2,\ \epsilon=1,\\
 D,& H=\pm2,\ \epsilon=-1,\\
 D-U,& H=0,\ \epsilon=1,\\
 D-3U-2vv^t,& H=0,\ \epsilon=-1.
 \end{cases} \tag{9}
\]
Pair the result with the identically transformed test vector and sum over the ordered passive strings and all labels. This defines $E_m$. The variant $D=vv^t=0$ will also be used for verification.

\subsection{Ordered definition of the adjacent form}
For an ordered passive string of length $n-1$, take a pair as above in order $n+1$ and one active slot $(s,t,P,Q)$ in order $n$. Put $h=h_1$, $g=h_2$, $\mu=t-h-g$. Only $|\mu|=1$ contributes. Use $M=m_1+m_2-\mu$ to define $P,Q,F$. The scalar connecting the ordered coefficients is
\[
 \frac{n\sqrt{3(n+1)}}{2}\,w\sqrt{\nu+1}\,F_M(L),\qquad
 w=-\ind_{t=g}\sqrt{\frac{j}{is}}+\ind_{h=-g}\frac{\sqrt{ij/s}}{s}
 -\ind_{t=h}\sqrt{\frac{i}{js}}. \tag{10}
\]
Apply $\mathcal I$ on the active slot and contract against the ordered test array in order $n+1$. Sum over every ordered active pair, passive string, $L$ and $t$ allowed by the constraints. This defines $A_n$. Exchange negates both $F$ and $\mathcal I$, so the two orders contribute equally.

\section{The matrix-free factorization}
Group terms by a sorted passive string $\sigma$ and sign sum $H$, keeping the output order $m=n+1$ fixed. Here $D(\sigma)$ denotes the number of distinct permutations of the passive string, with $D(\varnothing)=1$. A path is a distinct string with an active ordered pair followed by $\sigma$. At $H=0$ retain the positive sign first. Otherwise retain $i\le j$. Put $a=2$ except for $h=g$ and $i=j$, when $a=1$ and both distinct exponent orderings are retained. Let $B_n$ be the orthonormal invariant basis in order $n$ for the chosen branch, and $B_{8_a}$ the selected columns in order $n+1$. Use
\[
 J_c=B_{8_a}^*(\mathcal I\otimes I)B_n.
\]
In the active rows let $S$ select the $8_a$ coordinates. For path $d$ and orbit $o$ write
\[
 R_d=\sqrt{D(\sigma)/D(o)}\,\Pi\rho(\pi_d)Q_o,
 \qquad q_d=R_d x_o ,
\]
where $\Pi$ keeps the rows with nonzero $\kappa$. At each parent index $(t,L)$ use the corresponding one-slot path and write
\[
 R'_{tL}=\sqrt{D(\sigma)/D(o')}\,J_c\rho(\pi')Q_{o'},\qquad p_{tL}=R'_{tL}x_{o'}.
\]
An absent path contributes zero. The parent slot is determined by $s,t,L$ and the remaining weight, so its orbit address can be computed once. In (9) choose normalized even or odd combinations of reflected coordinates, using the middle coordinate only for the even branch. Store a zero placeholder for the missing odd coordinate if necessary.

\begin{theorem}[fused product]\label{result:theorem-7-fused-product}
Put $f_{dL}=\sqrt a F_{m_1+m_2}(L)$ and let $b_{dtL}$ be $a$ times (10), with absent terms set to zero. For each group perform the following operations with zero-initialized accumulators.
\begin{enumerate}
\item Gather $p_{tL}$. Compute each $q_d$ once and accumulate
\[
 z_{iL}\mathrel{+}= f_{dL}q_d,\qquad
 u_{tL}\mathrel{+}= b_{dtL}S q_d .
\]
Here $i$ is the retained split coordinate. For equal signs and $2i=s$, the odd contribution to $z$ cancels by exchange. The adjacent accumulator $u$ must still retain its terms because the change of relative weight supplies a second minus sign.
\item Compute $v=Gz$ separately for each $L$ and each row. Add $(R'_{tL})^*u_{tL}$ to the parent output.
\item Add to each orbit output
\[
 R_d^*\left(\sum_L f_{dL}v_{iL}+\sum_{t,L} b_{dtL} S^*p_{tL}\right).
\]
\end{enumerate}
Summing these operations over groups gives the diagonal and both adjacent blocks with unit multipliers. In the lowest order use only the diagonal part.
\end{theorem}

\par\noindent\textit{Proof.}
For any ordering of the passive slots the two ends of a summand are transformed by the same unitary permutation. The projections and pair operations on the active slots commute with that permutation. Thus all $D(\sigma)$ summands agree. Splitting this multiplicity equally between the two ends of (7) gives precisely $R_d$ and $R'_{tL}$. On the diagonal form, the normalized reflection or mixed-sign coordinate has coefficient $\sqrt2$ times one of two equivalent components. In the fixed case there is no index reduction, and projecting the sum of both exponent orderings already enforces parity. On the adjacent form each omitted ordering contributes equally by the two exchange signs in (10), giving the factor $a$. Proposition 6 identifies the only rows needed for this form, so dropping all zero pair rows is exact for both operations.

More explicitly let $F$ map the upper-order vector to $z$, let $B_0$ map it to $u$ and let $P_0$ map the lower-order vector to $p$. The group contributes the self-adjoint matrix
\[
 \begin{pmatrix}0&P_0^*B_0\\B_0^*P_0&F^*GF\end{pmatrix}.\tag{11}
\]
The three steps are its block multiplication. An orbit may occur in many groups, which explains the additive scatter.\fin

\subsection{Work, memory and shared outputs}
Suppose there are $P$ paths of widths $d_j$, $W$ retained split indices, at most $L_0$ values of $L$, and maximum parent width $d_*$. With $r,r_a$ from Proposition 6 the arithmetic cost of the direct version per group is
\[
 O\left(r\sum_{j=1}^P d_j+PrL_0+rL_0W^2+r_aL_0d_*\right).\tag{12}
\]
Indeed the first and last terms pay for applying the two types of orbit factors and their adjoints. Each path touches at most $L_0$ rows per sign choice. Specifically, if $p=p_1+p_2$ and $q=q_1+q_2$, both blocks need at most $1+\min(p,q)$ levels for that path. In the adjacent block the two residual exponents must be nonnegative and differ by one, so its maximal $L$ cannot exceed $\min(p,q)$. The middle matrix product uses $rL_0$ matrices of width at most $W$. The four variable-size buffers contain at most $2rWL_0+4r_aL_0$ scalars, besides local vectors of length $O(r+r_a)$. These bounds exclude persistent path records, coefficient tables and the input and output vectors. The supplementary implementation reserves buffers separately for each order.

For $b$ right-hand sides one can replace each scalar buffer entry by a row of length $b$. Work and temporary storage multiply by at most $b$ while all path indices remain shared. A conflict-free schedule follows by drawing a graph on groups with an edge if they update a common orbit in either order. Process independent sets sequentially by color, and groups of a single color in parallel. If each group writes at most $w$ orbits and an orbit receives contributions from at most $d$ groups, the maximum degree is at most $w(d-1)$, so a greedy schedule uses at most $1+w(d-1)$ barriers including the final one. This construction permits deterministic accumulation with a fixed ordering of colors. The timing comparisons use the serial single-vector algorithm. A separate test checks the parallel schedule by explicitly marking every written scalar within each color. The implementation colors each order separately and sums the resulting color counts. The single graph bound applies to a global coloring, or to each order with its own parameters.

\subsection{A Toeplitz variant}
\begin{proposition}\label{result:proposition-8}
For the family (9) the term $rL_0W^2$ in (12) can be replaced by
\[
 O(rL_0W\log(2W))
\]
in the arithmetic model, with $O(W)$ extra workspace for sequential row transforms.
\end{proposition}

\par\textit{Proof.}
On the unreduced index set put $D_s=\diag(i(s-i))$, $C_{ij}=1/(i-j)^2$ off the diagonal and $C_{ii}=0$. Entrywise expansion gives
\[
 D=2(D_s C+C D_s)+U-I .
\]
The Toeplitz products with $C$ are linear convolutions realized by zero padding to a circulant of size at least $2(s-1)$ and using the discrete Fourier transform. The other terms are diagonal or rank one. Both expansion from a reflection subspace and its adjoint cost $O(s)$, and $s=O(W)$ with the placeholder convention.\fin

The same factorization gives a simple norm estimate. If $\Delta G$ is the only error in a group then its contribution to the norm error is at most $\|F\|_2^2\|\Delta G\|_2$. An error $\Delta B_0$ contributes at most $\|P_0\|_2\|\Delta B_0\|_2$ by the signed singular-value decomposition of the off-diagonal block. These are absolute bounds, useful even for indefinite $G$.

\section{Symmetric powers without alternating binomial sums}
Let $U_N$ have row $l$, column $j$ equal to $U_{j,N-j}(l)$ from (8). The exponent index counts occurrences of the second vector in the basis numbered $0,1$. Define
\[
 Q=\begin{pmatrix}-\alpha&\beta\\ \beta&\alpha\end{pmatrix},\qquad
 C_N e_j=\sqrt{\frac{N-j}{N}}e_j\otimes e_0+
 \sqrt{\frac jN}e_{j-1}\otimes e_1 ,
\]
omitting zero terms at endpoints. Here $C_N$ denotes an isometric inclusion, unrelated to the involution $C$. Splitting the last factor of a normalized symmetric tensor according to its last bit gives
\[
 U_0=(1),\qquad U_N=C_N^t(U_{N-1}\otimes Q)C_N .\tag{13}
\]
Indeed the substitution on a single bit has columns $(-\alpha,\beta)^t$ and $(\beta,\alpha)^t$. Its tensor powers preserve the symmetric subspace, where the normalized monomial basis gives (8). This proves (13) and orthogonality of every $U_N$. Each entry costs at most four summands. For one index ratio all levels through $N$ require $O(N^3)$ work and $O(N^2)$ storage if only two adjacent levels are retained. Our application caches all requested levels, using $O(N^3)$ storage per index pair in the worst case.

\begin{theorem}[normwise error]\label{result:theorem-9-normwise-error}
Assume round-to-nearest with unit roundoff $u$, correctly rounded square roots and basic operations, exactly represented integer arguments, and no overflow or underflow. For $20u<1$ set $\gamma_{20}=20u/(1-20u)$. If $\widehat U_0=U_0$ and each entry in (13) is evaluated by the four-term formula, then
\[
 \|\widehat U_N-U_N\|_2\le
 \prod_{j=1}^N(1+2\gamma_{20}\sqrt j)-1.\tag{14}
\]
In particular the bound is $O(uN^{3/2})$ for $uN^{3/2}$ small.
\end{theorem}

\par\noindent\textit{Proof.}
Condition on the stored preceding matrix $X$. In each term of the next step the two inclusion factors and one entry of $Q$ each require a division and a square root. Each such factor incurs relative error bounded by two elementary rounding factors, since the square root of $1+\delta$ differs from one by at most $|\delta|$ for $|\delta|<1$. With three products and at most four additions, the standard product bound \cite{higham} gives componentwise absolute error bounded by
$\gamma_{20} C_j^t(|X|\otimes |Q|)C_j$,
where absolute values are entrywise. Because $C_j$ is isometric, its compression cannot increase Frobenius norm. The local norm error is therefore at most
$\sqrt2\gamma_{20}\|X\|_F\le 2\gamma_{20}\sqrt j\|X\|_2$.
The propagation of a preceding error has operator norm at most its original norm, since $Q$ is orthogonal. Consequently $e_j=\|\widehat U_j-U_j\|_2$ satisfies
$1+e_j\le(1+e_{j-1})(1+2\gamma_{20}\sqrt j)$, proving (14).\fin

\paragraph{Residual interpretation.}
Suppose the assembled mathematical operator is $H$ and a computed product satisfies $\|y-Hx\|\le\delta$ for a unit vector $x$. The spectral theorem gives
$\operatorname{dist}(\theta,\operatorname{spec}H)\le\|y-\theta x\|+\delta$.
For the computed transform, (14) also gives
$\|\widehat U_N^t\widehat U_N-I\|_2\le2e_N+e_N^2$.
The transform estimate alone does not include errors in the invariant basis, orbit sums or eigensolver. Our reported residuals use a fresh product and are numerical diagnostics.

\subsection{Subspace residuals and an exact diagonal test}
Let $X$ have $r$ columns and $\|X^*X-I\|_2\le\eta<1$. Suppose for a real number $\theta$ we know $\|HX-\theta X\|_2\le\varepsilon$. Then the closed interval about $\theta$ of radius $\varepsilon/\sqrt{1-\eta}$ contains at least $r$ eigenvalues counting multiplicities. Indeed otherwise some nonzero vector of $\operatorname{im} X$ is orthogonal to that spectral subspace, contradicting the bound on $\|(H-\theta I)Xv\|/\|Xv\|$. For a Ritz matrix $T$ one can use $\varepsilon=\|HX-XT\|_2+\|X\|_2\|T-\theta I\|_2$. A certified implementation must enclose both the residual and the loss of orthogonality. The numerical driver records absolute residuals for every returned pair and reports the relative residual divided by the absolute Ritz value when that value is nonzero. On a zero-dimensional branch it returns an empty list. For a structural zero operator it uses coordinate vectors for the requested zero modes.

An exact alternative is possible for the isolated two-slot operator. This also gives a test for the scale of a block preconditioner.

\begin{proposition}\label{result:proposition-10}
For $K\ge2$ the spectrum of $E_2$ in the plus space, up to zero padding, is the union of the generalized spectra of the following rational pencils. For $H=-2,0,2$ take each $L\ge0$ with $2L+|J-H|\le B-2$, and put
\[
 d=1+\left\lfloor\frac{B-2-|J-H|-2L}{2}\right\rfloor.
\]
Use the identity $S=I_{K-1}$ when $H=0$. Otherwise take one column $e_i+e_{K-i}$ per two-element reflection orbit and a single $e_i$ for each fixed point. The pencils are
\[
 -\frac{3d}{K}S^t(D+\sigma U)S-\lambda S^tS,\qquad
 \sigma=\begin{cases}-1&H=0,\\1&H=\pm2.\end{cases}\tag{15}
\]
The two-slot minus space is zero.
\end{proposition}

\par\noindent\textit{Proof.}
The invariant bilinear form is unique, symmetric and fixed under $C^{\otimes 2}$. Thus $\epsilon=1$ and $\kappa=3$. Before exchange reduction, (8) is orthogonal for each pair of total exponents. Fixing $J-H$ and retaining equal residual exponents leaves $d$ orthogonal rows for the given $L$. The signs in $F$ are column and row signs. The $d$ rows correspond to the distinct common residual exponents $0,\ldots,d-1$ and hence have disjoint total bidegrees. For different $L$ at a common total bidegree, the selected rows of (8) are orthogonal. The summed row therefore has squared norm $d$ and is orthogonal to the other summed rows. Exchange preserves these rows up to reversing the split and signs, so the row Gram matrix remains $dI$ on the prescribed reflection or mixed-sign space. Moving the row maps to the other side of (9) and using the unnormalized columns $S$ gives (15).\fin

At a nonsingular rational shift the negative inertia in (15) counts generalized eigenvalues strictly below that shift. This follows by congruence with $(S^tS)^{-1/2}$. Exact symmetric elimination needs only rational arithmetic. If all remaining diagonal entries vanish, a nonzero off-diagonal entry produces a pivot by adding one basis vector to another. Zero padding is inserted separately. This procedure certifies the isolated block only.

\section{Rational pencils for coupled orders}
The two-slot formula uses orthogonality to reduce the size of a pencil. In all orders there is another way to remove square roots, at the cost of working with a nonorthogonal basis. This gives an exact reference for small coupled examples.

\begin{theorem}\label{result:theorem-11}
For rational block multipliers, every finite operator in Section~\ref{sec:operator}, on either involution space, admits a rational symmetric generalized eigenvalue problem with positive definite Gram matrix. Its entire spectrum can be isolated by rational arithmetic, including multiplicities.
\end{theorem}

\par\noindent\textit{Proof.}
Change the sign of an ordered coefficient by $(-1)^{\sum_d\min(p_d,q_d)}$. In the diagonal form the two column signs in $F$ disappear and the row signs $(-1)^L$ cancel. In the adjacent form the sign of the parent is $(-1)^L$, so every sign outside the orthogonal polynomial transforms disappears there too. Passive signs cancel in both forms.

Realize the original orthonormal exponent coordinates by $(x^+)^p(x^-)^q/\sqrt{p!q!}$. For a slot of index $k$ use ordinary monomials in $z^\pm=x^\pm/\sqrt k$. Their squared norms are $p!q!/k^{p+q}$. For the active pair introduce the two-component variables
\[
 Z=(i z_1+jz_2)/s,\quad \rho=z_1-z_2,\qquad
 z_1=Z+(j/s)\rho,\quad z_2=Z-(i/s)\rho.
\]
The orthogonally normalized variables of (8) are $\sqrt s\, Z$ and $\sqrt{ij/s}\,\rho$. In the diagonal form take the coefficient of $(Z^+)^P(Z^-)^Q(\rho^+\rho^-)^v$. The multiplier converting it to normalized coefficients is
\[
 \frac{\sqrt{P!Q!}}{s^{(P+Q)/2}}\,v!\left(\frac{s}{ij}\right)^v.
\]
Sum over $v$. The leading square root is common at fixed $s,P,Q$ and is squared in the form. Reflection can be implemented by retaining the full list in its parity subspace. The normalized mixed-sign reduction contributes a factor two to the form when the positive sign is kept first. Thus the diagonal scalar computation is rational.

For the adjacent map the normalized residual coefficient $\sqrt{v+1}$ means multiplication by
\[
 w\sqrt{ij/s}\,\rho^\mu
 \exp\big((ij/s)\rho^+\rho^-\big),
 \tag{16}
\]
where $\rho^\mu$ denotes the selected coordinate, and the series is cut off at the budget. Indeed conversion of the term of order $v$ in normalized relative variables multiplies $1/v!$ by $\sqrt{(v+1)!v!}$. The parent monomial is evaluated at $Z$. The scalar $w\sqrt{ij/s}$ equals $-1$ for equal signs and $-(i/s)^2$ or $-(j/s)^2$ according as the mixed-sign parent matches the first or second sign. This proves rationality of the scalar polynomial operation.

Use the six off-diagonal matrix units and two successive diagonal differences
as a rational basis $b_1,\ldots,b_8$ for the internal space. Its Hermitian
Gram matrix for $2\tr(X^*Y)$, the swap, negative transposition and the bracket
and its adjoint are rational. In the orthonormal Hermitian basis the bracket
adjoint has entries $-\mathrm i f^{pab}$.
For the Casimir contraction use the nondegenerate complex bilinear form
$\beta_{ab}=2\tr(b_ab_b)$, which differs from the Hermitian Gram matrix
$2\tr(b_a^*b_b)$. With $(\beta^{ab})=(\beta_{ab})^{-1}$ the pair operator is
\[
 T=-\sum_{a,b}\beta^{ab}\,
          \operatorname{ad}(b_a)\otimes\operatorname{ad}(b_b).
\]
This agrees with the stated $f$-tensor formula in the orthonormal Hermitian
basis and has rational entries in the chosen basis. The projections onto
its simultaneous eigenspaces with the swap use polynomial interpolation
at the listed rational eigenvalues and the two parities. The two zero
channels may be kept together.

Scale every basis vector in order $a$ by $\mathrm i^a\sqrt{a!}$. The new Gram matrix remains rational. The product of (10) with $\mathcal I$ uses $n\sqrt{n+1}/2$ times the tensor with entries $f^{pab}$. Multiplying by the ratio of the scales in orders $n,n+1$ converts this to $n/2$ times the bracket adjoint. Explicitly, for $s_a=\mathrm i^a\sqrt{a!}$ and bracket $\mathcal B$,
\[
 \frac{s_n}{s_{n+1}}\frac{n\sqrt{n+1}}2 f
 =-\frac{\mathrm i n}{2}f=\frac n2\mathcal B^*.
\]
Equivalently, when using form entries one multiplies also by the new output
Gram matrix. Projection onto admissible ordered arrays is rational. In fact,
for the rational matrix $B_0$ of any basis of the constraint kernel and the
ambient Hermitian Gram matrix $M_0$, the orthogonal projector is
$B_0(B_0^t M_0 B_0)^{-1}B_0^t M_0$ on nonempty blocks.
The defining equations consist of permutation and involution equations
and the common kernel of the eight diagonal infinitesimal actions.
One may use the rational generators $b_a$ of $\mathfrak{sl}_3(\mathbb C)$:
connectedness and complexification identify this common kernel with the
compact-group fixed space. Choosing a rational basis of this kernel with
the other constraints gives the desired Gram matrix $D_0$ and symmetric
form $H_0$. The adjoints use the Hermitian inner product; the bilinear form
$\beta$ above is used only to express the invariant Casimir contraction.

Finally $\det(H_0-\lambda D_0)$ is a rational polynomial with real roots, since $D_0$ is positive definite. Square-free factorization and real root isolation finish the construction. No efficiency at large dimensions is asserted.\fin

\paragraph{An independent check.}
In the plus space through order three the invariant tensors may be taken as $\delta$ and $f$ with squared norms 8 and 24. In this real basis the phase $\mathrm i^a$ can be omitted and $\sqrt{a!}$ suffices. Sum over distinct ordered representatives of each label orbit, using the alternating sign at order three and omitting repeated labels there. The diagonal Gram entry is the orbit size times $a!$, the tensor norm squared and the product of monomial weights. For the adjacent form the contraction against $f$ gives 24 and the remaining common scalar is $\sqrt2\sqrt6\sqrt3=6$. This is the pencil used in the supplement at arbitrary weight. It is built directly from polynomial coefficients and does not use the matrix-free basis tables.

\section{Centre coordinates and exact multiplicities}
\label{sec:centre}
A repeated eigenvalue in a small interval need not be identified by a floating-point comparison. Two commuting polynomial variables provide an exact test. Fix the total index, the involution branch, the set of orders and all real block multipliers, independently of the budget and weight. Denote the operator of Section~\ref{sec:operator} by $H_{B,J}$ and its monic characteristic polynomial by $P_{B,J}$. An empty space contributes the polynomial one. Use the sign convention of the proof of Theorem 11.

For each ordered index list define two unit linear coordinates
\[
 Z_\pm=K^{-1/2}\sum_i\sqrt{k_i}\,x_i^\pm .
\]
The subspace independent of both coordinates, in an orthogonal completion of these two directions, is denoted by a superscript $0$. This is independence in the polynomial variables, not a condition on the coefficients of the labels.

\begin{theorem}[centre decomposition]\label{result:theorem-12-centre-decomposition}
The centre-independent spaces reduce the operators. With empty summands omitted there is a unitary equivalence
\[
 H_{B,J}\simeq \bigoplus_{a,b\ge0} H^0_{B-a-b,J-a+b}.
 \tag{17}
\]
In particular the following is exact polynomial division:
\[
 P^0_{B,J}=\frac{P_{B,J}P_{B-2,J}}{P_{B-1,J-1}P_{B-1,J+1}}.
 \tag{18}
\]
Write $m_{B,J}(\lambda)$ for the multiplicity of a real number. For every integer $r\ge1$,
\[
 m_{B,0}(\lambda)\ \ge\ 2m_{B-r,r}(\lambda)-m_{B-2r,0}(\lambda).
 \tag{19}
\]
If $m_{B-2r,0}(\lambda)=0$, each occurrence on the right at weight $r$ supplies two independent copies at weight zero.
\end{theorem}

\par\noindent\textit{Proof.}
In the normalized monomial metric an orthogonal change of coordinates preserves the inner product. The orthogonal summands are obtained by multiplying centre-independent polynomials by $Z_+^a Z_-^b/\sqrt{a!b!}$. The two centre coordinates are preserved by simultaneous permutations of the slots and their labels. The projection onto each such summand therefore commutes with both symmetries and with the group action.

For each pair, first rotate into its centre and relative variables. The total centre is now the same linear combination of the pair centre and passive variables on both sides of a merge, with coefficient $\sqrt{s/K}$ on the pair centre. In the new sign convention the diagonal operation contracts equal relative exponents, acts on the split index, and uses the adjoint contraction for synthesis. Its tangential action is the identity before budget projection. In particular the matrix in (9) is independent of the tangential exponents. The adjacent operation in (16) also acts only on the relative variable after identifying the parent with the pair centre. Thus a further rotation among the tangential variables separates $Z_\pm$ in both operations. For fixed $a,b$ the two cutoffs on either side of each block are exactly those with $B$ decreased by $a+b$ and $J$ decreased by $a-b$. The same is true of the adjoint. This proves (17). Cancelling the terms with $a\ge1$ or $b\ge1$ by inclusion and exclusion gives (18).

Simultaneously change $h$ to $-h$ and exchange the two exponent variables in each slot. This is a linear unitary map from weight $J$ to weight $-J$. It interchanges the equal-sign channels and acts by $\epsilon\,\mathrm{rev}$ on the mixed-sign vector. The latter commutes with (9). In (10) the scalar $w$ is unchanged and the relative coordinate is exchanged. Hence the map intertwines the operators. In (17) at weight zero, the subspace with $b\ge r$ carries $H_{B-r,r}$. Its reflection, with $a\ge r$, carries the same spectrum. Their intersection carries $H_{B-2r,0}$. Taking the dimension of the sum inside the $\lambda$-eigenspace proves (19).\fin

\paragraph{An exact check of the relative subspace.}
In the variables $z_i^\pm=x_i^\pm/\sqrt{k_i}$, translation of all $z_i^+$ by a common scalar has generator $\sum_i\partial_{z_i^+}$, with a second generator for the minus variables. Their joint kernel is the space independent of $Z_+,Z_-$, since the displacements are unchanged and the two centre coordinates translate by $\sqrt K$ times the corresponding scalar. The script \texttt{centre\_polynomial.py} differentiates the signed ordered orbit sums explicitly and forms a rational basis matrix $N$ for this joint kernel. With rational forms $H,D$, it checks
\[
 HN=DN R,\qquad R=(N^tDN)^{-1}N^tHN
\]
on the nonempty kernel and computes its characteristic polynomial directly. For the two- and three-slot plus system it uses diagonal multipliers $-2/3,5/7$ and adjacent multiplier $11/13$. Twelve parameter choices, including empty and nonzero-weight spaces, satisfy (18) coefficient by coefficient. At $(K,B,J)=(4,4,0)$ the full and relative dimensions are 33 and 16. The polynomial on each side after cross multiplication has degree 36.
\paragraph{Counting the forced repetitions.}
Write $d_{B,J}=\dim H_{B,J}$, where dimension refers to the underlying space. At weight zero all summands of (17) with $a<b$ have partners with $b<a$. Their total dimension on just one side is
\[
 P=\sum_{j\ge0}\left(d_{B-2j-1,1}-d_{B-2j-2,0}\right).
 \tag{20}
\]
Indeed at $a=j$ the condition $b>j$ is obtained by subtracting the region $a\ge j+1$, $b\ge j+1$ from $a\ge j$, $b\ge j+1$. Thus the characteristic polynomial has a square divisor of degree $2P$, and the number of distinct eigenvalues is at most $d_{B,0}-P$. The square divisor is a product over the summands and may itself have repeated roots. For rational multipliers it can be taken over the rationals by (18). For the full example of orders two through five at $(K,B,J)=(14,11,0)$, (6) and (20) give
\begin{center}\small
\begin{tabular}{@{}crrr@{}}\toprule
Branch & Dimension & $P$ & Distinct eigenvalues, upper bound\\\midrule
$+$ & 1,966,932 & 533,777 & 1,433,155\\
$-$ & 1,850,795 & 497,909 & 1,352,886\\\bottomrule
\end{tabular}
\end{center}
The two branches together have at most 2,786,041 distinct eigenvalues. This counts forced copies with multiplicity. It identifies neither their locations nor how many different roots they represent.

\paragraph{Three double eigenvalues.}
Take the plus branch, orders two and three, the full form (9) and both multipliers one. Set $I_m=((m-2)10^{-10},(m+2)10^{-10})$. In each row the spectrum of $H_{B,0}$ in $I_m$ consists of one eigenvalue of multiplicity exactly two. The last three columns give counts below the two endpoints for $(B,0)$, $(B-2,2)$ and $(B-4,0)$ respectively.
\begin{center}\small
\begin{tabular}{@{}rrrccc@{}}\toprule
$K$&$B$&$m$& Full & Weight two & Intersection\\\midrule
14&4&$-1059780067562$&$(2,4)$&$(0,1)$&$(0,0)$\\
6&6&$-731951749678$&$(1,3)$&$(0,1)$&$(0,0)$\\
8&6&$-1071421852755$&$(1,3)$&$(0,1)$&$(0,0)$\\\bottomrule
\end{tabular}
\end{center}
The counts are computer-assisted. For the rational pencil of Theorem 11 the supplementary program \texttt{centres.py} encloses every Schur pivot of $H_0-xD_0$ away from zero at each listed endpoint, using outward multiples of $2^{-160}$. The number of negative pivots is the required count by congruence. Appendices D and E give the arithmetic, explicit intertwiners and a second construction using rational contraction and integer radii. In each case the smaller pencil contributes a simple eigenvalue in the interval, while the intersection contributes none. Formula (19) with $r=2$ forces multiplicity at least two for that very eigenvalue. The full count leaves room for no other occurrence. This proves equality without identifying any algebraic root by its decimal expansion.

\section{Exact centre filters and positive block preconditioning}
\label{sec:filter}
The centre decomposition gives a filter without computing eigenvectors of
$H$. Throughout this section $B\ge2$, and every included order is at least
two. On a zero-dimensional space all assertions about actions have their
empty-space interpretation. In rational variables put
\[
 \mathcal N=\sum_{\epsilon=\pm}Z_\epsilon\partial_{Z_\epsilon}
 =\frac1K\sum_{\epsilon=\pm}\sum_{i,j}k_i z_i^\epsilon
       \partial_{z_j^\epsilon}.
 \tag{21}
\]
This operator is intrinsic to the fixed index tuple. Simultaneously permuting
indices and slots transports it to the corresponding tuple.

\begin{theorem}[centre projector]\label{result:theorem-13-centre-projector}
The operator $\mathcal N$ is self-adjoint in the polynomial metric,
commutes with $H_{B,J}$, and has integer spectrum in $\{0,\ldots,B-2\}$.
The orthogonal projector onto the centre-independent subspace is
\[
 \Pi_0=\prod_{r=1}^{B-2}\left(I-\frac{\mathcal N}{r}\right).
 \tag{22}
\]
An empty product is the identity. For a fixed order $n$, let $E$ be the
isometry (7), let $U$ apply an orthogonal completion of the centre direction
in each of the two coordinate families on every ordered index tuple, and
let $P$ discard every monomial with a nonzero exponent in either centre.
Then
\[
 \Pi_0=E^*U^*PUE.\tag{23}
\]
One may construct $U$ with $n-1$ two-coordinate rotations per family. Suppose
that each computed forward or backward stage satisfies
$\|\widehat R(v)-Rv\|_2\le\rho\|v\|_2$ for every input $v$,
where $R$ is its exact orthogonal action.
If $E,E^*$ and $P$ are applied exactly, the resulting approximation satisfies
\[
 \|\widehat\Pi_0(v)-\Pi_0v\|_2
 \le \big((1+\rho)^{4(n-1)}-1\big)\|v\|_2.\tag{24}
\]
For a direct sum of orders take the largest of the individual bounds.
\end{theorem}

\textit{Proof.}
In the orthogonal monomial decomposition of Theorem 12,
$\mathcal N$ is the scalar $a+b$ on the summand of centre bidegree $(a,b)$.
This proves self-adjointness, commutation and the spectral range.
The scalar polynomial in (22) is one at zero and zero at every other
possible eigenvalue. This is finite-dimensional spectral interpolation.
The change of coordinates and truncation in (23) retain exactly that
zero eigenspace; transporting by the orbit isometry proves (23).
Successively combining a partial weighted centre with the next slot gives
$n-1$ orthogonal rotations. There are two families and two directions, hence
$4(n-1)$ possibly inexact isometries. After $t$ stages the error divided by the input norm is at most $e_t$,
where $e_0=0$. If $v_t$ and $\widehat v_t$ are the exact and computed
intermediate vectors, then $\|\widehat v_t\|_2\le(1+e_t)\|v_0\|_2$.
Applying the stage hypothesis to this actual input gives
$e_{t+1}\le e_t+\rho(1+e_t)$. Induction gives
$e_t\le(1+\rho)^t-1$. Exact contractions $E,E^*,P$ can only reduce
the bound. This argument also covers input-dependent rounding errors.\fin

Formula (22) is exact over the rationals and requires repeated sparse
applications of (21), but it can suffer cancellation in floating point.
Formula (23) supplies a different implementation. Theorem 9 bounds errors
in constructing its symmetric-power matrices; errors in applying those
matrices must also be included in $\rho$. Theorem 13 does not include
approximate orbit bases, projector input/output rounding outside those
rotations, or eigenvalue iteration. A dense eigendecomposition of a
numerical projector is used only in the small benchmark below, not asserted
as a scalable realization of (23).
For example, if a stored $q\times q$ stage matrix $\widetilde R$ obeys
$\|\widetilde R-R\|_2\le\varepsilon$, the usual componentwise
matrix-vector bound with $\gamma_q=qu/(1-qu)$, $qu<1$, permits
\[
 \rho=\varepsilon+\gamma_q\sqrt q(1+\varepsilon).
\]
Indeed $\||\widetilde R|\|_2\le\|\widetilde R\|_F
\le\sqrt q(1+\varepsilon)$. This uses the no-overflow and no-underflow
rounding model of \cite{higham}, and still excludes errors outside the stages.

\subsection{Exact dimension reduction}
By (17), separately for each order and involution branch,
\[
 d^0_{B,J}=d_{B,J}-d_{B-1,J-1}-d_{B-1,J+1}+d_{B-2,J}.
 \tag{25}
\]
At $(K,B,J)=(14,11,0)$ this gives the following exact dimensions.
\begin{center}\small
\begin{tabular}{@{}ccrrr@{}}\toprule
Branch & Order & Full & Centre-independent & Removed\\\midrule
$+$&2&1,367&121&1,246\\
$+$&3&22,580&3,952&18,628\\
$+$&4&428,953&122,318&306,635\\
$+$&5&1,514,032&619,372&894,660\\
$-$&2&0&0&0\\
$-$&3&22,868&3,952&18,916\\
$-$&4&251,751&72,258&179,493\\
$-$&5&1,576,176&637,708&938,468\\\midrule
\multicolumn{2}{l}{Total}&3,817,727&1,459,681&2,358,046\\\bottomrule
\end{tabular}
\end{center}
The reduction is an exact dimension statement. It is not a measured
speedup or a claim that all omitted eigenvalues can be ignored: the full
spectrum is recovered from the lower-budget and shifted-weight relative
blocks in (17), not from $H^0_{B,0}$ alone. In the plus branch the relative
order-two part has dimension 121 and the other relative orders have
combined dimension 745,642. The minus branch has no order-two part.
A small exact example makes the spectral distinction concrete. With
$K=2$, $B=4$, $J=0$, $c=+$, only order two, and diagonal multiplier one,
the full and same-budget relative characteristic polynomials are
\[
 \lambda^5(\lambda-3)(\lambda-3/2)(\lambda+3/2)^2,
 \qquad \lambda^3(\lambda-3).
\]
Thus the single relative block omits $-3/2$ and $3/2$.
The program \texttt{su3\_r2\_checks.py} verifies both polynomials over the
rationals, obtaining the relative space from the joint derivative kernel.

\subsection{A streamed sufficient condition for a positive preconditioner}
Write a finite self-adjoint operator in a specified orthonormal basis as
\[
 H^0=\begin{pmatrix}A&C\\C^*&B_0\end{pmatrix}.
\]
Here $A$ is the relative order-two block and $B_0$ contains the remaining
orders. The following theorem also applies to any such two-block
matrix, independently of the tensor construction.

\begin{theorem}[block lower bound and positive inverse]\label{result:theorem-14-block-lower-bound-and-positive-inverse}
Suppose both blocks are nonempty. Let
\[
 g_A=\min_i\bigl(A_{ii}-\sum_{j\ne i}|A_{ij}|\bigr),\qquad
 g_B=\min_i\bigl((B_0)_{ii}-\sum_{j\ne i}|(B_0)_{ij}|\bigr),
 \quad c_0=\sqrt{\|C\|_1\|C\|_\infty}.
\]
Then, writing
\[
 L=\min(g_A,g_B)-c_0,\qquad
 L_*=\frac{g_A+g_B-\sqrt{(g_A-g_B)^2+4c_0^2}}{2},
\]
one has $L\le L_*\le\lambda_{\min}(H^0)$. For any $\delta>0$, set
$s=L-\delta$ and
\[
 \tau=\frac{\tr(B_0-sI)}{\dim B_0},\qquad
 M=\diag\bigl((A-sI)^{-1},\tau^{-1}I\bigr).
 \tag{26}
\]
Then $\tau>0$ and $M$ is positive definite. The same conclusion holds with
$s=L_*-\delta$. If only the first block is absent, choose $s<g_B$ and use
$\tau^{-1}I$ with $\tau=\tr(B_0-sI)/\dim B_0$; if only the second is absent,
use $(A-sI)^{-1}$ with $s<g_A$. If both are absent, the space is zero and
there is no eigenvalue problem or preconditioner to construct.
\end{theorem}

\textit{Proof.}
Gershgorin's theorem \cite{hj} gives $A\succeq g_AI$ and $B_0\succeq g_BI$.
The induced-norm inequality gives $\|C\|_2\le c_0$. Consequently the
quadratic form on $(x,y)$ is at least
\[
 g_A\|x\|^2+g_B\|y\|^2-2c_0\|x\|\|y\|,
\]
whose lower bound on the unit sphere is the least eigenvalue $L_*$ of
$\left(\begin{smallmatrix}g_A&-c_0\\-c_0&g_B\end{smallmatrix}\right)$.
The inequality $2\|x\|\|y\|\le\|x\|^2+\|y\|^2$ also gives $L$.
Both $L$ and $L_*$ are at most $g_A$ and $g_B$, so the shifted diagonal
blocks are positive definite. Their inverse and the positive scalar
$\tau^{-1}$ prove the conclusion.\fin

These are standard matrix inequalities, recorded to specify a usable
preconditioner, rather than a new general spectral theorem. An entry stream
for the displayed basis suffices to accumulate row and column absolute sums,
diagonals and the trace using linear auxiliary storage, without retaining
$B_0$ in CSR form. If the stream presents additive contributions rather than
combined entries, summing their absolute values gives conservative upper
bounds for the off-diagonal row sums and the two norms; the proof still
applies. This observation is conditional on having that entry stream in the
\emph{relative orthonormal basis}. The original orbit paths alone do not
establish an inexpensive change to that basis. Neither (23) nor (26) proves
a complexity bound for producing all relative entries at large dimension.
Exact or outward-rounded bounds give a rigorous shift certificate;
unrounded floating-point row sums by themselves do not.

The preconditioner is admissible for a block preconditioned eigenvalue
method such as LOBPCG \cite{knyazev}. Positive definiteness alone supplies
no uniform convergence rate or improvement over the identity. Appendix F
compares the two runs on identical finite matrices and initial subspaces,
including failures to attain the requested tolerance. No eigensolve of the
1,459,681-dimensional relative system is claimed here.

\section{Discussion}
The character calculation applies to all tensor orders. Separating the centre gives an exact count of the copies forced by reflection, even when the matrix is too large for direct eigenvalue isolation. A rational pencil becomes expensive well before the matrix-free product exhausts memory. Scalable certification of ordered eigenvalues would require additional control of the complementary spectral subspace and of accumulated arithmetic errors. The algorithm uses a row subset selected by the bracket and a diagonal pair form which vanishes on both ten-dimensional summands. For a different pair form with nonzero components there, these rows must be retained. At larger tensor orders the formation of an explicit basis of $W_n$ may itself become the dominant cost. Formula (6) remains usable without that basis. The index width determines the cost of the local convolution independently of the orbit reduction.

\paragraph{Data availability.}
Appendices A--F give the numerical report, the arithmetic behind the counts and the centre-filter/preconditioner checks. All programs and reference data are embedded as plain text in the single-file source. After extraction, \texttt{bash reproduce.sh} runs the complete suite. Run \texttt{python multiplicity.py} and \texttt{python centres.py} in the supplement for the large dimension count and the three double eigenvalues, respectively. The proofs do not depend on measured timings or floating-point ranks.

\paragraph{Use of computational tools.}
AI tools assisted the mathematical investigation, proof review, literature
search, implementation, reproducibility checks and preparation of this
manuscript. Exact certificates and independently implemented finite checks
are supplied where stated. The proofs have not been formalised in a proof
assistant; finite tests do not replace the all-degree and asymptotic arguments.

\begin{center}
{\Large\bfseries Numerical tests and exact certificates}
\end{center}
The timing comparisons use serial direct pair blocks. A separate implementation checks the Toeplitz formula on local blocks. Measured errors describe the reference runs. Machine, compiler and library choices can affect floating-point values, storage and timing. The integer and rational counts are independent of these measurements.
\appendix
\section{Numerical verification}
The large coupled examples use orders two through five and $J=0$. Sections C--E also consider the first two orders and nonzero weights. The supplement implements (1), (4) and (5) in integer arithmetic. It computes (5) by extracting the coefficient of $x^{\lambda+(2,1,0)}$ in the three-variable Vandermonde determinant times the product of power sums prescribed by the cycle lengths. The two trace calculations agree on all 139 cycle types of orders zero through ten. For the real invariant basis, we close products of the invariant bilinear form, the alternating and symmetric cubic tensors and their tree contractions under slot permutations. An orthogonal basis is obtained by singular value decomposition. Its dimensions and pair row counts agree with Proposition 6. The largest recorded basis and pair-identity discrepancy in the table generator is below $5.2\times10^{-14}$ in Frobenius norm.

\subsection{Testing the polynomial transforms}
For the equal-index pair $(1,1)$ one can first sum the signed integer coefficients of $(t+1)^j(t-1)^{N-j}$ exactly, with column index $j$, then scale once by
$\sqrt{\binom Nj/(2^N\binom Nl)}$. Write $U^{\rm ref}$ for the result after floating-point scaling. The following errors are spectral norms.
\begin{center}\small
\begin{tabular}{@{}rrr@{}}\toprule
$N$ & $\|\widehat U_N-U^{\rm ref}\|_2$ & $\|\widehat U_N^t\widehat U_N-I\|_2$\\\midrule
16&$1.41\times10^{-15}$&$2.97\times10^{-15}$\\
32&$2.72\times10^{-15}$&$5.45\times10^{-15}$\\
64&$4.93\times10^{-15}$&$9.70\times10^{-15}$\\
96&$7.49\times10^{-15}$&$1.49\times10^{-14}$\\
128&$9.67\times10^{-15}$&$1.93\times10^{-14}$\\
160&$1.24\times10^{-14}$&$2.47\times10^{-14}$\\\bottomrule
\end{tabular}
\end{center}

\subsection{Ordered and sparse comparisons}
For $(K,B)=(5,6),(5,7),(6,7),(7,7)$ and both versions of (9), a reference expands all ordered strings and contracts the original tensors without the involution reduction. It evaluates (8) by binomial expansion. We compare the full sorted spectra for multipliers $(1,0),(0,1),(1,1),(0.313,-4.28)$, the three adjacent singular-value lists and an additional order-dependent diagonal shift $(0,0,1,2)$. The maximum relative Euclidean errors across 32, 24 and 8 comparisons are below $9.1\times10^{-15}$, $8.7\times10^{-15}$ and $8.7\times10^{-15}$ respectively. The tests overlap since costs six and seven select the same arrays at weight zero.

For the full operator with both multipliers one, we independently assemble compressed sparse rows (CSR) from all pairs of paths in (11) using the same small factors. After combining duplicates we omit entries of modulus at most $10^{-12}$. The largest discarded Frobenius norm is below $3.73\times10^{-11}$. Over four seeded vectors per case and two CSR products, the maximum relative action discrepancy is below $4.51\times10^{-15}$. The table reports median milliseconds per vector in 15 interleaved batches, excluding setup. Each batch uses five products below dimension 5,000 and one otherwise.
\begin{center}\small
\begin{tabular}{@{}lcrrrrr@{}}\toprule
$K,B$&$c$&Dimension&CSR entries&Fused&C++ CSR&SciPy CSR\\\midrule
7,7&$+$&1,464&90,632&0.094&0.056&0.058\\
7,7&$-$&1,032&51,098&0.073&0.030&0.032\\
8,8&$+$&22,138&5,353,186&1.889&4.376&4.349\\
8,8&$-$&18,113&4,406,265&1.556&3.499&3.518\\
10,8&$+$&61,888&24,055,717&5.292&20.974&20.363\\
10,8&$-$&53,196&21,582,228&4.688&18.432&18.321\\
12,8&$+$&140,755&77,404,740&12.296&68.702&64.146\\
12,8&$-$&124,662&72,188,178&10.432&63.396&64.992\\\bottomrule
\end{tabular}
\end{center}
In each case all three eigensolvers use identical starting vectors and a tolerance of $10^{-10}$. Relative residuals recomputed with the unpruned fused product are below $7.32\times10^{-11}$. The smallest two cases favor CSR. All measurements use direct local products in (9).

\paragraph{Zero-threshold comparison.}
The preceding timings use a positive threshold. For an additional comparison we retain every nonzero entry after accumulation in double precision, keeping the same operator, vectors, tolerance and residual evaluation. The code \texttt{unpruned.sh} reruns all eight cases, with zero discarded Frobenius norm in every case. The table gives the number of stored entries and upper bounds on the largest relative product discrepancy for the four seeded inputs over both CSR implementations.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}\toprule
$K,B$&Entries $(+)$&Entries $(-)$&Error $(+)$&Error $(-)$\\\midrule
7,7&116,262&59,082&$4.37\times10^{-16}$&$3.97\times10^{-16}$\\
8,8&7,685,963&5,813,358&$6.97\times10^{-16}$&$7.22\times10^{-16}$\\
10,8&34,888,613&29,227,729&$8.69\times10^{-16}$&$8.83\times10^{-16}$\\
12,8&113,127,697&99,701,841&$9.86\times10^{-16}$&$1.03\times10^{-15}$\\\bottomrule
\end{tabular}
\end{center}
Across these 24 solves the relative residuals in the original fused action are below $7.32\times10^{-11}$. Accumulation order can change the rounded coefficients. The two implementations share small local factors, and a zero threshold does not make either implementation exact in real arithmetic.

\paragraph{Complex vectors.}
The real kernels extend to complex vectors by applying them separately to the real and imaginary parts. The interface \texttt{Op.mv} implements this decomposition. At $(K,B)=(5,6)$ the script \texttt{complex\_check.py} uses both branches, both diagonal forms and the four multiplier pairs above. It checks $H(\mathrm i x)=\mathrm i Hx$, complex linearity and the Hermitian identity, and compares the product with the dense matrix formed from real basis vectors and with an unpruned CSR assembly. All 16 tests use a tolerance of $10^{-12}$. The dense test checks the interface. The CSR test shares local factors with the fused algorithm. The timing tables use real inputs.

\subsection{A larger test}
At $(K,B,J)=(14,11,0)$, formula (6) and the orbit construction give
\begin{center}\small
\begin{tabular}{@{}crrrrr@{}}\toprule
$c$ & Order 2 & Order 3 & Order 4 & Order 5 & Total\\\midrule
$+$&1,367&22,580&428,953&1,514,032&1,966,932\\
$-$&0&22,868&251,751&1,576,176&1,850,795\\\bottomrule
\end{tabular}
\end{center}
The two branches together have dimension 3,817,727. The numbers of groups are 188,099 and 188,100. The four main buffers across orders reserve 1,606 and 1,168 doubles respectively, excluding permanent data and local arrays. Peak process memory during solution was approximately 704 and 667 MiB. We requested two algebraically smallest Ritz pairs per branch using implicitly restarted Lanczos, subspace dimension 26 and tolerance $10^{-10}$. The first reported values were $-508.645353831$ and $-289.002064255$. The largest relative residual among the four pairs was below $1.01\times10^{-10}$. We make no inference on multiplicity or certified ordering from these residuals. No CSR matrix was formed at this size.

\section{Additional checks of the character and block formulas}
\subsection{Exact traces}
For each $D=2,\ldots,7$ the script \texttt{folding.py} evaluates the two rows of Theorem 4 by multivariate Laurent arithmetic and compares them with (5) using the Murnaghan--Nakayama rule on beta numbers. All $6\times139=834$ comparisons for cycle types of orders zero through ten agree. Taking stabilizer averages over the partitions of each multiplicity gives 417 sign tests at $D=3,5,7$. In particular a transposition in order three has twisted trace $-2$ at $D=3$ even though the identity trace is zero. These checks use no sampled group elements.

\paragraph{An orbit count without cycle-index extraction.}
For orders two through five, \texttt{orbit\_check.py} evaluates products of traces of traceless matrices along the cycles of derangements. The exact evaluation ranks $1,2,8,32$ reach the invariant dimensions from (5), so the selected functions form bases. Permutations conjugate the cycle labels, and negative transposition inverts them with factor $(-1)^n$. Rational basis conversion recovers the characters of all 152 permutations in these four groups. A recursion enumerates sorted label strings by multiplicity and applies the stabilizer averages. This reproduces both branch dimensions and both values of (20) without using the coefficient extraction in (6). The evaluation points select a basis by a verified nonzero minor.

\subsection{Two-slot inertia}
At $K=14$, $B=11$, $J=0$ there are 121 coordinates in the pencils of (15) and 1,367 in the source. The remaining 1,246 eigenvalues are zero padding. The following intervals are outward decimal roundings of exact rational brackets obtained by symmetric elimination and bisection. Counts refer only to the 121 coordinates.
\begin{center}\small
\begin{tabular}{@{}lrrcc@{}}\toprule
 & Left & Right & Below left & Below right\\\midrule
Minimum & $-508.590430806779$ & $-508.590430806777$ &0&1\\
Maximum & $318.800219623954$ & $318.800219623956$ &120&121\\\bottomrule
\end{tabular}
\end{center}
The program \texttt{audit\_tables.py} also counts directly at the four printed decimal endpoints. The rational endpoints in \texttt{inertia.jsonl} are less than $10^{-12}$ apart. The two extreme roots are simple. For a separate check, forming the full two-slot matrix by applying the streamed operator to coordinate vectors and comparing its sorted spectrum with all padded pencils gave maximum absolute errors below $2\times10^{-12}$ at $(5,6),(8,8),(14,11)$. The displayed certificates do not apply to the coupled Ritz values.

\subsection{A block iteration}
At $(8,8)$ we used a three-column locally optimal block preconditioned conjugate gradient iteration with seed 4405, tolerance $2\times10^{-8}$ and at most 180 iterations. In the plus branch take the preconditioner $(I+E_2/\rho)^{-1}$ on the first block with $\rho=1.01\|E_2\|_2$ and the identity elsewhere. It is positive definite. This experiment uses a dense factorization of the isolated first block. The minus branch has no such block. Products are counted per vector including a fresh application to all three final vectors. For the returned matrix $X$ and diagonal Ritz matrix $T$, the residual column below gives $\|HX-XT\|_2/\|T\|_2$.
\begin{center}\small
\begin{tabular}{@{}llrrr@{}}\toprule
Branch & Preconditioner & Products & Least Ritz value & Residual\\\midrule
$+$ & Identity &107&$-195.743368285$&$5.67\times10^{-11}$\\
$+$ & First block &75&$-195.743368285$&$6.05\times10^{-11}$\\
$-$ & Identity &115&$-100.929406994$&$1.61\times10^{-10}$\\\bottomrule
\end{tabular}
\end{center}
The count omits work to construct and factor the first block. This example gives no uniform iteration bound. All three residuals are floating-point diagnostics.

\subsection{Shared-output scheduling}
We greedily assign colors separately in each upper order, using the first address of every orbit written by the group in either order. A second pass marks every scalar in every destination interval. It rejects any overlap between distinct groups of the same color. We process the orders sequentially, with one barrier per color and four private buffers per worker. The group arithmetic is extracted verbatim from the serial implementation by \texttt{parallel\_build.py}. This checks the schedule independently of the timing comparisons.

The following counts sum the number of colors over orders. With a fixed input per case, runs requesting one, two and four OpenMP threads gave byte-identical outputs within each case. The last column compares the reordered product to the original serial traversal using the relative Euclidean norm.
\begin{center}\small
\begin{tabular}{@{}crrrr@{}}\toprule
$(K,B)$ & Branch & Dimension & Colors & Difference\\\midrule
$(8,8)$ & $+$ &22,138&52&$2.59\times10^{-16}$\\
$(8,8)$ & $-$ &18,113&48&$3.20\times10^{-16}$\\
$(14,11)$ & $+$ &1,966,932&128&$3.64\times10^{-16}$\\
$(14,11)$ & $-$ &1,850,795&125&$4.02\times10^{-16}$\\\bottomrule
\end{tabular}
\end{center}
Values are rounded up. Reproducibility here concerns one build, input and machine. The colors change the summation order relative to the original code. The tests give no speedup guarantee.

\section{Exact spectra of small coupled pencils}
Here only orders two and three are included. Both block multipliers are one, $J=0$, and $c=+1$. We use the full form (9). The script \texttt{rational.py} forms the two rational matrices of Theorem 11, computes the monic characteristic polynomial of $D_0^{-1}H_0$, and isolates the real roots to rational intervals of width at most $10^{-13}$. The independent interval check in \texttt{checkroots.py} decomposes the polynomial into square-free factors indexed by multiplicity. Integer Horner evaluation verifies a sign change or an exact point root in each disjoint interval. The multiplicities sum to the degree, proving completeness for the supplied polynomial.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}\toprule
$(K,B)$ & Dimension & Distinct roots & Nullity & Maximum absolute difference\\\midrule
$(4,4)$ &33&19&12&$4.45\times10^{-14}$\\
$(5,4)$ &48&29&16&$7.11\times10^{-14}$\\
$(4,6)$ &144&79&39&$1.16\times10^{-13}$\\\bottomrule
\end{tabular}
\end{center}
In the reference run the last column bounds the maximum difference between the root midpoints converted to double precision and the sorted eigenvalues obtained by applying the streamed operator to every coordinate vector, symmetrizing and diagonalizing. The integer and rational steps are independent of this comparison. All polynomial coefficients, endpoints and multiplicities are in \texttt{recorded/reference/rational.jsonl}.

\paragraph{Reproducibility.}
The archive includes the sources, integer trace checks and recorded outputs. After extraction, run \texttt{bash reproduce.sh} from the directory containing the recovered README. The driver runs the serial, parallel, complex-vector and certification checks. The original timing reference run used an AMD EPYC 9V74, one BLAS thread, GCC 14.2 with C++17, Python 3.12.16, NumPy 2.3.5 and SciPy 1.17.0. Timings depend on hardware and load. The implementation packs passive identifiers into 16-bit fields and uses signed 32-bit offsets. The C++ tests cover orders two through five at $J=0$. The bounds $K\le48$, $B\le32$ are necessary input checks for this implementation. Arrays must also fit the offset ranges and available memory. The mathematical formulas have no such size restriction.

\section{Certified counts at the lower edge}

For three larger examples in the same two-order plus space, we use only rational shifts and inertia. The form matrices $H,D$ are those of the previous section, with $D$ positive diagonal. For a shift $x$, the number of eigenvalues below $x$, counted with multiplicity, is the negative inertia of $H-xD$ by congruence with $D^{-1/2}$. We certify these counts without computing a characteristic polynomial.

\paragraph{Interval elimination.}
The script \texttt{certify.py} represents a closed interval by integer endpoints divided by $S=2^{160}$. For a rational input $u$ the endpoints are $\lfloor Su\rfloor$ and $\lceil Su\rceil$. Subtraction uses opposite endpoints. For a product form all four endpoint products, divide by $S$ and round the minimum down and the maximum up. For a pivot with endpoints $a,b$ and $0\notin [a,b]$, the reciprocal has enclosing integer endpoints
\[
 \left\lfloor S^2/b\right\rfloor,\qquad \left\lceil S^2/a\right\rceil .
\]
All these operations use unbounded integers. Choose an active row with the fewest stored entries, breaking ties by index. If the pivot encloses zero, stop without a certificate. Otherwise count its sign and update the symmetric trailing block by subtracting the interval enclosure of the outer product of the pivot column divided by the pivot. Missing entries outside the current sparsity pattern are exact zeros. The update inserts every pair within the pivot neighborhood.

Inductively the exact Schur complement is enclosed at every step. Each scalar elimination is a congruence separating the pivot from that complement. Thus a completed run proves invertibility and the reported negative count for the exact rational pencil. No simplicity or gap assumption is used.

\paragraph{Counts.}
Each decimal centre $m$ below is exact. The two shifts are $m\pm2\cdot10^{-10}$. The last two columns give the counts at the left and right endpoints.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}\toprule
$(K,B)$ & Dimension & $m$ & Left & Right\\\midrule
$(14,4)$&333&$-203.4532452743$&0&1\\
& & $-128.6872512526$&1&2\\
& & $-105.9780067562$&2&4\\
$(6,6)$&360&$-95.7915080628$&0&1\\
& & $-73.1951749678$&1&3\\
$(8,6)$&672&$-146.8048273576$&0&1\\
& & $-107.1421852755$&1&3\\\bottomrule
\end{tabular}
\end{center}
The first interval for each pencil isolates its smallest eigenvalue. A count difference of two alone leaves equality undecided. The additional calculation below resolves all three cases. All fourteen shifts also gave the same counts in a separate floating-point diagonalization of the symmetrized streamed action. The exact counts concern orders two and three only. No global ordering is inferred for the large four-order test.

Run \texttt{python certify.py} in the supplement for the interval proof, or append \texttt{--compare} after the main replay to include the numerical comparison.

\section{Testing the two centre embeddings}
For the large example, \texttt{multiplicity.py} first uses the ordinary and twisted permutation traces to evaluate (6) at the smaller budgets and weights. It then computes all summand dimensions by inclusion and exclusion in (18). The two sums on $a=b$ are 899,378 and 854,977. The two sums on $a<b$ are 533,777 and 497,909, matching (20). These are exact dimensions, independent of the numerical eigensolver.

\paragraph{The three small pencils.}
Use the final interval of each row group in the preceding section. Its centre equals the integer $m$ of the article multiplied by $10^{-10}$. For the same $K$, set $X=H_{B-2,2}$ and $Y=H_{B,0}$, identifying operators with their spaces when taking dimensions. Theorem 12 uses the intersection $H_{B-4,0}$. The table lists dimensions and the joint rank of the two maps into $Y$.
\begin{center}\small
\begin{tabular}{@{}rrrrrr@{}}\toprule
$K$ & $B$ & $\dim X$ & $\dim Y$ & Intersection & Joint rank\\\midrule
14 & 4 & 7  & 333 & 0 & 14\\
6  & 6 & 46 & 360 & 5 & 87\\
8  & 6 & 78 & 672 & 7 & 149\\\bottomrule
\end{tabular}
\end{center}
For each $X$ the certified endpoint counts are $(0,1)$, and on each intersection they are $(0,0)$. Run \texttt{python centres.py} in the supplement. The script reruns the corresponding counts for $Y$ as well. Together with (19) this proves the multiplicity assertions of the article.

As a check of the basis conventions, form $Q$ by multiplication by $(\sum_i k_i z_i^-)^2$ and $Q'$ by following $Q$ with the reflection of Theorem 12. To expand an orbit sum, increment the minus exponent at positions $i,j$ for every ordered choice, allowing $i=j$, with coefficient $k_i k_j$. For $Q'$ then flip the signs and exchange the exponents. Sort the word and include the sign of the sorting permutation in order three, dropping repetitions there. Multiply by the input orbit size divided by the output orbit size. This ratio follows by counting the ordered input terms and distributing the result over the ordered output orbit. The tensor and factorial factors of Theorem 11 cancel within an order.

In rational arithmetic the program verifies $YQ=QX$ and $YQ'=Q'X$ column by column, using $D_0^{-1}H_0$ for each action. These maps need not be isometries. In (17) each map is a shift times nonzero scalars constant on each summand. The program also computes the ranks of the separate and concatenated columns modulo 1009. The separate ranks equal $\dim X$. The joint lower bounds equal $2\dim X$ minus the intersection dimension from (17), which supplies the matching upper bounds. Ignoring the intersection would give incorrect ranks in the last two examples.
\paragraph{A second rational construction and elimination.}
The script \texttt{second\_pencil.py} starts with ordered integer compositions of the index and the two exponent totals. It constructs the two- and three-slot matrices independently, retaining both mixed-sign orientations in the diagonal blocks. In the adjacent form it expands the test monomial in $Z,\rho$ by successive multiplication by linear factors. Set $g=ij/s$. If the two relative exponents are $v+1,v$ in either order, pairing the term of degree $2v+1$ in (16) with that monomial yields the factor
\[
 \frac{g^v}{v!}\,\frac{(v+1)!\,v!}{g^{2v+1}}
 =\frac{(v+1)!}{g^{v+1}}
\]
in addition to $w\sqrt{g}$ and the tangential metric. This evaluates the form from the opposite side of the merge. All entries of $H$ and $D$ agree exactly with the first construction in the three cases of Section C and the nine spaces tested in Sections D and E, including the empty intersection.

The independent count stores integer centres and radii in units of $10^{-90}$ and reverses the tie order in choosing pivots of equal sparsity. In scaled units, let $X,Y,P$ lie within $u,v,e$ of integers $x,y,p$, respectively. Require $|p|>e$. With $xy=zp+r$, one has
\[
 \left|XY/P-z\right|\le
 \frac{|r|+|x|v+|y|u+uv+|z|e}{|p|-e}.
\]
This follows by expanding $XY-zP$ about the centres. Round the bound up to an integer and add it to the radius of the trailing entry being updated. The same congruence argument as in Section D applies. This gives identical counts at the fourteen full-space shifts and the twelve additional shifts in the lower-budget spaces. Only the equality test imports the first matrix generator.
\section{Centre filters and finite preconditioner comparisons}
\label{app:filter}
\paragraph{Exact identities and independent checks.}
The program \texttt{centre\_filter.py} constructs (21) directly in the rational
orbit basis. In six two-order plus spaces, it checks the Gram self-adjointness
of $\mathcal N$, its commutator with the rational action, every column of the
idempotence relation (22), annihilation by $\mathcal N$, and the trace (25).
The cases are $(K,B)=(4,4),(5,4),(4,6),(14,4),(6,6),(8,6)$ at weight zero.
The independent dimension program \texttt{centre\_dimensions\_audit.py}
uses the character formula to check all 1,152 parameter choices consisting of an order
$2\le n\le5$, a branch, $0\le B\le11$ and $|J|\le B$, at $K=14$.
Every relative dimension is nonnegative, and summation over all centre
bidegrees exactly reconstructs the full dimension. The large dimension table
in Section~\ref{sec:filter} is also checked with integers.
The program \texttt{centre\_projector\_audit.py} builds the same projector
independently by expanding normalized ordered monomials under a Householder
rotation and discarding the centre exponents. The comparison covers all
1,590 columns of those six pencils. The maximum Euclidean column difference
in the current replay is below $9.71\cdot10^{-16}$. A separate two-coordinate
check at degrees 32, 64, 128 and 192 compares the isometric symmetric-power
recurrence with the binomial formula for the one-dimensional retained
monomial projector. The maximum projector and orthogonality discrepancies
are below $7.92\cdot10^{-16}$ and $6.30\cdot10^{-15}$ respectively.
These are diagnostics for the listed cases. The mathematical proof is
Theorem 13; a finite grid is a regression test and not its proof.

\paragraph{Support and independent anchors.}
An earlier version used the cutoff $|J|\le B-n$
in \texttt{centre\_reduction.py}, returning zero outside that range.
This is a substantive boundary error, despite its successful 588-point
reconstruction log. At $K=14,n=2,c=+$ it returned zero instead of seven for
$(B,J)=(2,2)$; at $(3,1)$, which lies inside its old test domain, its
four-term relative dimension was 26 instead of 19. The reason is that
finite differencing and summing the same truncated sequence can telescope
even when that sequence is not the dimension of the stated space.
The corrected script uses $|J|\le B$ and covers the full 1,152-point grid.

The additional program \texttt{centre\_support\_audit.py} directly enumerates
unordered two-slot label strings for $2\le K\le14$, $0\le B\le5$ and
$|J|\le B$: 468 counts, without the character or cycle-index calculation.
For six cases it also forms the two translation derivatives by differentiating
the distinct ordered terms of each orbit sum, and computes their joint kernel
over the rationals. These independent constructions give, in particular,
full dimension 39 and relative dimension 19 at $(K,B,J)=(14,3,1)$.
The negative controls reject both historical wrong values. These checks
anchor the corrected support to the actual spaces instead of using the
reconstruction identity alone.

The independent \texttt{orthogonal\_filter.py} uses successive two-axis
rotations as in the proof of Theorem 13, independently of the Householder
implementation above. It compares the same 1,590 columns and also tests
three index ratios at degrees 32, 64, 128 and 192. The program
\texttt{centre\_block\_krylov.py} constructs the relative basis both from the
number-operator projector and from an exact joint derivative kernel; it
compares principal angles, dense spectra and seven-column CSR products in
$(K,B)=(4,4),(4,6),(6,6)$. Its diagonal positive preconditioner is only a
baseline. It need not decrease the column count. The reported dense
reference values are floating-point values, and actual residuals,
requested-tolerance flags and warning texts are retained separately.

\paragraph{Matched finite comparisons.}
For the six cases below, \texttt{streaming\_preconditioner.py} constructs the
same rational two- and three-order plus pencil as \texttt{second\_pencil.py}.
It normalizes by the positive diagonal Gram matrix and obtains a relative
orthonormal basis separately in each order by a dense eigendecomposition of
the exact rational projector converted to floating point. Both solver paths
then use exactly the same reduced matrix, starting block, requested absolute
residual tolerance $2\cdot10^{-11}$ and 300-iteration cap. They differ only in
whether $M$ in (26), with $\delta=1$, is applied. Fresh matrix products give
the final residuals. These small tests do not implement a large streamed
relative-basis construction. The reference column counts from the present
independent replay are:
\begin{center}\small
\begin{tabular}{@{}rrrrrr@{}}\toprule
$K$&$B$&Relative dimension&Order two&Identity columns&Preconditioned columns\\\midrule
4&4&16&10&87&83\\
4&6&45&17&383&363\\
6&6&121&27&125&119\\
8&6&233&37&143&130\\
10&6&383&47&239&186\\
12&6&571&57&573&387\\\bottomrule
\end{tabular}
\end{center}
The current replay used an Intel Xeon Platinum 8573C, one BLAS thread,
Python 3.12, NumPy 2.3.5, SciPy 1.17.0 and OpenBLAS 0.3.30.
Counts exclude setup and factorization and may depend on the numerical
library and rounding path. The numerical projector has a highly repeated
eigenvalue one, so its selected orthonormal basis can rotate across LAPACK
implementations; even a fixed coordinate seed need not represent the same
abstract initial vectors on different machines. Within each paired run the
matrix and initial subspace are identical. In particular, for $(12,6)$ the fresh maximum
absolute residuals are approximately $4.94\cdot10^{-11}$ and
$3.70\cdot10^{-11}$ respectively; both runs report nonconvergence warnings
and neither attains the requested tolerance. That row is a comparison at a
fixed iteration budget, not evidence of an acceleration to the prescribed
accuracy. The program records the actual convergence flag and warning text
for every run, instead of asserting that preconditioning must improve the
count or meet an inherited numerical bound.

An earlier implementation had reported a preconditioned residual below
$2.1\cdot10^{-11}$ for every case and byte-for-byte solver-log reproducibility.
The independent replay falsifies that assertion, even with the same package
versions and one BLAS thread. It does not contradict the exact lower-bound
or positive-definiteness statements. The revised benchmark checks those
structural properties and compares against dense spectra, but reports
iteration outcomes as measured data. It also compares seven-column products
against CSR storage of the same reduced matrix. A fresh product residual is
a numerical diagnostic, not an outward-rounded spectral certificate.

\clearpage

\section{Reproducing the results from the submission source}
\label{sec:reproduce}
The source archive contains a single \texttt{main.tex}. Its article body and
bibliography compile with a standard pdf\LaTeX{} installation including
Latin Modern. For example, run
\begin{Verbatim}[fontsize=\small]
pdflatex -halt-on-error main.tex
pdflatex -halt-on-error main.tex
\end{Verbatim}
All programs, exact certificates and reference data are embedded after the
article as inert TeX comments. They are not executed during typesetting.
The extraction code at the beginning of the source verifies the embedded
manifest and every file before writing the \texttt{reproduction} directory.
In a fresh writable directory containing the submitted \texttt{main.tex}, run
\begin{Verbatim}[fontsize=\small]
sed -n '8,33s/^% //p' main.tex | python -I
cd reproduction
bash reproduce.sh
\end{Verbatim}
The recovered \texttt{main.tex} is the article body. The root
\texttt{README.md} maps each calculation to the statements above, and
\texttt{SHA256SUMS} lists the exact input bytes. Keep Python and C++
assertions enabled. The suite creates fresh output directories and leaves
the distributed reference data unchanged. Reproduction requires no external
data or network access. The interpreter, numerical libraries and compiler
are runtime dependencies, specified in the extracted documentation. The root
\texttt{requirements.txt} pins the Python libraries for both suites.

The entry point includes the exact character calculations, rational pencils,
certified inertia counts, ordered-versus-reduced comparisons, centre tests
and the large finite numerical examples. Appendices A--F state their
mathematical and numerical scope. Its successful final line is
\begin{Verbatim}[fontsize=\small]
ALL INVARIANT TENSOR STRUCTURAL CHECKS PASSED;
SEE SOLVER CONVERGENCE FLAGS
\end{Verbatim}
The actual log prints this message on one line. Structural success does not
assert that every iterative solve attains its requested tolerance. Read the
individual residuals and convergence flags; in particular the last case in
Appendix F has two unsuccessful convergence flags at the stated iteration cap.
Timings, memory measurements and iteration counts are machine dependent.
The exact identities and certified rational inertia counts are separate
from these floating-point comparisons.

The root entry point also runs all additional renewed-review diagnostics
in a separate fresh working copy before its final success message. To rerun
only those diagnostics, use
\begin{Verbatim}[fontsize=\small]
bash supplement/independent_review/replay.sh
\end{Verbatim}
The documentation identifies every finite test, exact or numerical, and
includes claim-by-claim proof reviews and the actual literature-access limits.
One invocation of the root entry point runs all executable checks distributed
with this submission. These tests do not replace the proofs of the general
statements.

\end{document}